\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype,booktabs,array}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\supp}{\operatorname{supp}}
\DeclareMathOperator{\asc}{asc}

\title{Elementary unimodality for natural unit interval graphs}
\author{Mingchang Liu}
\thanks{Corresponding author: Mingchang Liu, Georgia Institute of Technology,
225 North Ave NW, Atlanta, GA 30332, USA.
Email: \texttt{mliu416@gatech.edu}.
ORCID: \href{https://orcid.org/0009-0005-3830-8742}{0009-0005-3830-8742}.}
\date{}
\begin{document}
\begin{abstract}
We prove that every elementary coefficient of the chromatic quasisymmetric
function of a natural unit interval graph is a nonnegative, palindromic,
unimodal polynomial. This establishes the elementary-unimodality assertion
of Shareshian and Wachs. More precisely, if $e$ is the number of edges and
$c(q)$ is an elementary coefficient, then $v^{-e}c(v^2)$ is a nonnegative
integral combination of irreducible $\mathfrak{sl}_2$ characters.
Coefficientwise positivity alone does not give this conclusion: the
character decomposition must have a common grading center. Building on
existing triangular quantum-torus charts and their section formalism, we
construct explicit rigid quiver potentials whose Jacobian algebras have
nilpotent arrow ideals. This nilpotence forces the relevant cohomological
support to be projective. Purity and hard Lefschetz then supply centered
wall characters. A semistability bound makes comparisons across mutations
finite in each relevant degree. These comparisons identify the selected
symmetric polynomial as a chamber value of a section of the original
diagram, whose coefficients inherit the centered-character property.
The argument applies to all partitions and imposes no
connectedness assumption or restriction on the number of vertices.
\end{abstract}
\maketitle
\section{Introduction}

The chromatic symmetric function records the sizes of color classes in a
proper coloring \cite{Stanley}. Its quasisymmetric refinement also records how the colors
are ordered along the edges. For natural unit interval graphs this refinement
is symmetric, and its expansion in the elementary basis is conjectured to
have a particularly rigid shape: each coefficient should increase to the
middle of its grading and then decrease symmetrically. The purpose of this
paper is to establish that shape by constructing centered Lefschetz
characters for the individual elementary coefficients.

We write $\N=\{0,1,2,\ldots\}$. Let $h:[n]\to[n]$ be weakly increasing, with $i\le h(i)\le n$.
The associated \emph{natural unit interval graph} $G(h)$ has vertex set
$[n]=\{1,\ldots,n\}$ and edges $\{i,j\}$ for $i<j\le h(i)$.
For a proper coloring $f:[n]\to\Z_{>0}$, define
\[
 \asc_G(f)=\#\{\{i,j\}\in E(G): i<j,\ f(i)<f(j)\}.
\]
Its chromatic quasisymmetric function is
\begin{equation}\label{intro:cqf}
 X_G(\mathbf x;q)=\sum_{f\text{ proper}}q^{\asc_G(f)}
                     x_{f(1)}\cdots x_{f(n)}.
\end{equation}
For these graphs, Shareshian and Wachs proved that
\eqref{intro:cqf} is symmetric in $\mathbf x$ \cite{SW}.
Write $e_k=\sum_{i_1<\cdots<i_k}x_{i_1}\cdots x_{i_k}$,
$e_\lambda=\prod_i e_{\lambda_i}$, and
\[
 X_G(\mathbf x;q)=\sum_{\lambda\vdash n}c_{G,\lambda}(q)e_\lambda(\mathbf x).
\]

\begin{theorem}\label{intro:main}
Let $G$ be a natural unit interval graph and put $e=|E(G)|$.
For every partition $\lambda$ of $|V(G)|$, there are nonnegative integers
$a_{G,\lambda,j}$ such that
\begin{equation}\label{intro:intervals}
 c_{G,\lambda}(q)=
 \sum_{j=0}^{\lfloor e/2\rfloor}
 a_{G,\lambda,j}\,q^j(1+q+\cdots+q^{e-2j}).
\end{equation}
Consequently every elementary coefficient is nonnegative, palindromic
about $e/2$, and unimodal.
\end{theorem}

Zero coefficients are allowed. There is no connectedness assumption and no
restriction on the number of vertices. The one-vertex graph has coefficient
$1$; with the usual convention $X_{\varnothing}=1$, the empty graph also
satisfies the assertion.

At $q=1$, the corresponding Stanley--Stembridge positivity problem
\cite{SS} is
proved by Hikita \cite{Hikita}, with another proof by
Griffin--Mellit--Romero--Weigl--Wen \cite{GMRWW}. These results do not
assert coefficientwise elementary unimodality in $q$.
The positivity and unimodality assertions were proposed together by
Shareshian and Wachs \cite[Conjecture~1.3]{SW}. The general positivity result
is claimed in the unrefereed September 2026 preprint \cite{OAI}; that theorem does
not assert elementary unimodality. Earlier graded unimodality results include the families of Cho--Huh,
abelian Hessenberg graphs, melting lollipops, and $K$-chains and almost-$K$-chains
\cite{CH,AN,HNY,Tom}. The present conclusion concerns all natural unit interval
graphs and all partitions $\lambda$ simultaneously. Log-concavity is
strictly stronger and fails in general \cite[Theorem~1.2]{Kafidov}.

The geometric connection with regular semisimple Hessenberg varieties gives
Schur unimodality \cite{SW,BC,GP,KL}. It does not by itself give
\eqref{intro:intervals}: a Lefschetz operator on the whole graded
representation need not respect a decomposition into Young permutation
modules. We instead seek a Lefschetz character for each scalar polynomial
$c_{G,\lambda}$. This distinction determines the objects used in the proof.

For $a\ge1$, put
\[
 [a]_v=v^{1-a}+v^{3-a}+\cdots+v^{a-1}.
\]
This is the character of the $a$-dimensional irreducible
$\mathfrak{sl}_2$-module. We call a Laurent polynomial \emph{of Lefschetz
type} if it is a nonnegative integral combination of the $[a]_v$.
Such polynomials are closed under sums and products, by direct sums and
tensor products of representations. Our proof establishes
\begin{equation}\label{intro:centered}
 v^{-|E(G)|}c_{G,\lambda}(v^2)\quad\text{is of Lefschetz type}.
\end{equation}
The common center in this statement is essential. Coefficientwise
nonnegativity does not imply unimodality; nor does a sum of Lefschetz
characters with unrelated grading shifts. All strings in
\eqref{intro:centered} have center zero.

\subsection{The mechanism of the proof}

The triangular graph charts of \cite{OAI} replace elementary coefficients
by coefficients of symmetric polynomials evaluated in a quantum torus.
Choose an order-preserving induced copy of $G$ in $\Gamma_D$ with
$D\ge |V(G)|$, and let $u$ be the sum of its vertex vectors. For
$\lambda\vdash |V(G)|$, Lemma~\ref{chart:coefficient} gives
\begin{equation}\label{intro:bridge}
 v^{-|E(G)|}c_{G,\lambda}(v^2)=[X^u]m_\lambda(Y),
\end{equation}
where $m_\lambda$ is a monomial symmetric polynomial and the alphabet $Y$
is defined by independent sets of the larger chart. Thus the problem is to
control the grading of a specified quantum-torus coefficient.

The exponents in \eqref{intro:bridge} are vectors of the lattice $L$
spanned by the chart vertices. The differences of time-consecutive chart
vertices, the \emph{gap roots}, are the vertices of the \emph{gap quiver}
$Q_D$, which has $\Omega(\gamma,\gamma')$ arrows $\gamma\to\gamma'$ when
this number is positive. A dimension vector of $Q_D$ is therefore a vector
of $L$, and the skew form of $Q_D$ is the restriction of the form $\Omega$
defining the quantum torus. Varying a real stability condition on
representations of a quiver with potential on $Q_D$ produces walls in the
dual of $L$; each wall carries a series in the completed quantum torus
built from BPS characters (a quantum scattering diagram). A
\emph{section} assigns an element of the completed torus to each chamber,
the values in adjacent chambers differing by conjugation by the wall
series. The proof has four steps.
\begin{enumerate}
\item \emph{A nilpotent rigid potential} (Section~\ref{pot:section}).
Our new input is a rigid polynomial potential on $Q_D$ with a cut. Two
terminating path reductions give ordinary arrow-ideal nilpotence.
\item \emph{Lefschetz wall factors} (Section~\ref{geo:section}).
Nilpotence makes the entire support of the associated BPS sheaves
projective. Their cohomology forms the primitive graded contribution to
cohomological Donaldson--Thomas invariants of quiver representations; its
weight character supplies the wall multiplicities. Scaling the cut arrows
makes the potential homogeneous of weight one; the purity and
hard-Lefschetz results of \cite{DMSS} then give centered Lefschetz wall
multiplicities.
\item \emph{Sections and transport} (Section~\ref{mut:section}).
Incoming coefficients give triangular coordinates on sections; a finite
recursion with centered Lefschetz jumps shows that the sections
$\Theta_m$ normalized by these coordinates have Lefschetz-type
coefficients in the original chart (Theorem~\ref{mut:lefschetz}). A chart rotation moves the
bridge with smallest phase and mutates the gap quiver; we transport the
diagram along rotations. A mutation reverses one positive root, placing
the old and new series in different completions. The absence of a simple
subobject or quotient bounds the coefficient in that root direction,
reducing comparison to finite Laurent polynomials, and formal Hall
mutation preserves the support needed for subsequent rotations.
\item \emph{The selected section} (Section~\ref{sec:sections}).
The rotations identify $m_\lambda(Y)$ as the original all-negative
chamber value of $\Theta_{x_\lambda}$, where
$x_\lambda=\sum_i\lambda_id_i$ and the $d_i$ are the chart anchors
(Theorem~\ref{sec:monomial}).
\end{enumerate}
Steps 3 and 4 adapt the transport and section arguments of
\cite[Sections~4--5]{OAI}. Section~\ref{assembly:section} combines them
with \eqref{intro:bridge} to prove \eqref{intro:centered}. Only the original
chart needs geometric Lefschetz multiplicities, not every formally mutated
potential.

The graph alphabet, triangular charts, rotations and selected-monomial
argument are inherited from \cite[Sections~2, 4--5]{OAI}. The ingredients
from that framework used in the proof of Theorem~\ref{intro:main} are
established below with explicit conventions; those citations record their
source. The additional inputs here are ordinary
nilpotence of the rigid cut potential, its BPS Lefschetz property, and
Hall-supported transport. We do not use the positivity proof of
\cite[Section~3]{OAI}: the same Lefschetz construction gives positivity
and unimodality within the inherited combinatorial framework.

A related manuscript by the author, \emph{Lefschetz characters under
quantum-torus reordering} (2026), proves Lefschetz preservation when
products of quantum dilogarithm factors are refactored in the opposite
slope order, for arbitrary input characters in a rank-two quantum torus.
Its graph application assumes the wall/section formalism and the
graph-coefficient extraction identities of \cite{OAI}. The present proof instead
constructs a nilpotent rigid cut potential and establishes the required
support, transport and section identities for its stability diagrams;
it does not use that reordering theorem.

Lefschetz positivity for quantum cluster monomials is known
\cite{Davison2018}; see also \cite[Corollary~4.40]{DMSS} for
nondegenerate cut potentials. We do not identify the selected sections
with cluster monomials. For general quantum theta coefficients,
Davison--Mandel establish positivity and a weaker pre-Lefschetz
property; their general Lefschetz assertion is a further conjecture
\cite[Conjecture~1.4]{DM}. A stability diagram from a potential need not
coincide with the cluster scattering diagram
\cite[Remark~4.12]{DM}. We therefore prove the section identification for
our transported stability diagrams, without assuming that coincidence.

\section{Graph alphabets and triangular charts}\label{chart:section}

We first explain the coefficient identity \eqref{intro:bridge}. The
construction and proofs in this section follow
\cite[Propositions~2.2--2.3 and Lemma~5.1]{OAI}. We include the ingredients
that determine the signs, the order on exponents, and the chart used later.
The independent-set sums belong to the noncommutative poset-symmetric
framework of Hwang \cite{Hwang} and
Blasiak--Eriksson--Pylyavskyy--Siegl \cite{BEPS}; the two-color involution goes back to
\cite[Lemma~4.4 and Theorem~4.5]{SW}.

\subsection{The quantum torus of an ordered graph}
Let $\Gamma$ be a natural unit interval graph. Let $L$ be the free lattice
on its vertices, using the same letter for a vertex and its basis vector.
Define an alternating form by
\[
 \Omega(b,a)=
 \begin{cases}1,&a<b\text{ and }\{a,b\}\in E(\Gamma),\\
 0,&a<b\text{ and }\{a,b\}\notin E(\Gamma).
 \end{cases}
\]
The centered quantum torus has basis $X^m$ for $m\in L$ and multiplication
\begin{equation}\label{chart:torus}
 X^mX^{m'}=v^{\Omega(m,m')}X^{m+m'}.
\end{equation}
All coefficients initially lie in $\Q(v)$. Define
\begin{equation}\label{chart:independent}
 E_k=\sum_{\substack{I\subseteq V(\Gamma)\text{ independent}\\|I|=k}}
         X^{\sum_{a\in I}a},\qquad E_0=1.
\end{equation}

\begin{lemma}\label{chart:commuting}
The elements $E_k$ commute pairwise.
\end{lemma}
\begin{proof}
A summand of $E_rE_s$ is an ordered pair of independent sets $(I,J)$.
Vertices in $I\cap J$ are isolated in the graph induced by $I\cup J$.
In the induced graph on $I\mathbin{\triangle}J$, an edge cannot span
an intermediate vertex: interval closure would join that vertex to both
endpoints, contradicting the independence of its color class. Thus all
edges join consecutive vertices, and the components are increasing
alternating paths. Swap the two colors on each
component with an odd number of vertices, and leave the even components
unchanged. This is an involution that exchanges $|I|$ and $|J|$.
An odd component has an even number of edges; their alternating
contributions to $\Omega(\sum I,\sum J)$ sum to zero. Its color swap
therefore preserves the quantum weight. The exponent $\sum I+\sum J$
also stays fixed. The involution pairs the summands of $E_rE_s$ with
those of $E_sE_r$, with equal weights.
\end{proof}

If the independence number is at most $D$, the commuting assignment
$e_k(Y)=E_k$ defines evaluation of symmetric polynomials in $D$ formal
variables; in particular $m_\lambda(Y)=0$ when $\ell(\lambda)>D$.
The notation $Y$ denotes this homomorphism, not roots in the torus.

\begin{lemma}[The selected coefficient]\label{chart:coefficient}
Let $Y$ denote evaluation in $D$ variables by $e_k(Y)=E_k$ for
$1\le k\le D$. Suppose $G$ is an order-preserving induced subgraph of
$\Gamma$, and let $u$ be the sum of its vertex vectors. If
$D\ge |V(G)|$, then
\begin{equation}\label{chart:coefficient-eq}
 [X^u]m_\lambda(Y)=v^{-|E(G)|}c_{G,\lambda}(v^2)
 \qquad(\lambda\vdash |V(G)|).
\end{equation}
\end{lemma}
\begin{proof}
Use a finite commuting color alphabet $z_1,\ldots,z_s$. Since the $E_k$
commute, the dual Cauchy identity gives
\[
 \prod_{j=s}^{1}\left(\sum_{k=0}^{D}E_kz_j^k\right)
       =\sum_\lambda m_\lambda(Y)e_\lambda(z_1,\ldots,z_s).
\]
The product on the left is taken in decreasing color order. To obtain
$X^u$, the chosen independent sets must partition precisely the selected
vertices. They are the color classes of a proper coloring of $G$.
By \eqref{chart:torus}, an edge contributes $v$ when its smaller vertex
has the smaller color and $v^{-1}$ otherwise. The coefficient of $X^u$
on the left is consequently
$v^{-|E(G)|}X_G(z_1,\ldots,z_s;v^2)$. Comparing elementary coefficients
and then taking $s\ge |V(G)|$ proves the identity.
\end{proof}

\subsection{A chart containing every graph}
\begin{definition}\label{chart:triangular}
Fix $D\ge1$. There are anchors $d_i$ at time $i$, $1\le i\le D$, and
bridges $b_{j,i}$ at time $i+\theta_{j,i}$, $1\le j\le i<D$.
Choose distinct phases in $(0,1)$ in the following increasing order:
\begin{equation}\label{chart:phase-order}
 (D-1,D-1);\quad (D-2,D-2),(D-2,D-1);\quad\cdots;\quad
 (1,1),(1,2),\ldots,(1,D-1).
\end{equation}
Join two vertices when their times differ by less than one. This ordered
graph is the triangular chart $\Gamma_D$. The bridges $b_{j,i}$ lie on
\emph{level} $i$, between the anchors $d_i$ and $d_{i+1}$, and $j$ is the
\emph{row} of $b_{j,i}$.
\end{definition}
There are $T_D=D(D+1)/2$ vertices. Its time-ordered lists concatenate as
\begin{equation}\label{chart:lists}
 d_i,b_{i,i},b_{i-1,i},\ldots,b_{1,i},d_{i+1}
 \qquad(1\le i<D).
\end{equation}
For $D=3$, phase order is $(b_{2,2},b_{1,1},b_{1,2})$, whereas time
order is $(d_1,b_{1,1},d_2,b_{2,2},b_{1,2},d_3)$. Time order defines
the gap basis; smallest phase selects the next rotation in
\S\ref{sec:sections}.
Every independent set has at most $D$ vertices: times in such a set differ
by at least one and lie in $[1,D]$. The anchors form an independent set
of size $D$, so the independence number is exactly $D$.

\begin{lemma}\label{chart:embedding}
Every natural unit interval graph on $n$ vertices occurs as an
order-preserving induced subgraph of some $\Gamma_D$ with $D\ge n$.
\end{lemma}
\begin{proof}
For the empty graph there is nothing to embed. Start with a nonintegral
rational time $t_1$. We realize the remaining vertices by increasing rational times
$t_1<\cdots<t_n$, with edges exactly at distances less than one and
with no distance equal to one. Suppose the first $k-1$ times have been
chosen. The earlier neighbors of $k$ form a suffix $s,s+1,\ldots,k-1$.
If this suffix is nonempty, choose
\[
 \max\{t_{k-1},t_{s-1}+1\}<t_k<t_s+1,
\]
omitting $t_{s-1}$ when $s=1$. This interval is nonempty: the previous
embedding gives $t_{k-1}<t_s+1$ when $s<k-1$, and the case $s=k-1$
is immediate. If there are no earlier neighbors, take
$t_k>t_{k-1}+1$. These choices realize exactly the required edges.
Within each open interval avoid integral times and the finitely many
previous fractional parts.

Translate all times by an integer so that their integer parts are at
least $n$, and take $D$ larger than every such integer part. Assign the
selected vertices, in increasing order of fractional part, to distinct
rows $n,n-1,\ldots,1$. Each assigned row is available at its vertex's
level. This assignment respects \eqref{chart:phase-order}; unselected
phases can be inserted between the chosen ones. Thus the selected bridge
times are exactly the $t_k$, and their induced graph is $G$.
\end{proof}

Let $C$ be the set of successive differences in \eqref{chart:lists}, the
\emph{gap roots}. Together
with $d_1$, they form a basis of $L$. Put
\[
 C^+=\sum_{c\in C}\N c,\qquad
 a\le_C b\ \Longleftrightarrow\ b-a\in C^+.
\]
Every interval $[a,b]_C$ is finite. Every vertex $z$ satisfies
$z-d_1\in C^+$, and every gap root has total vertex degree zero. Hence any
homogeneous symmetric polynomial $P$ of degree $N$ satisfies
\begin{equation}\label{chart:cone-support}
 \supp P(Y)\subseteq Nd_1+C^+.
\end{equation}
This is an assertion about exponents, with no assumption on coefficient
signs. The free-cone order will make all subsequent coefficient
recursions finite at a fixed target.

\section{A polynomial potential for the triangular gap quiver}
\label{pot:section}

We construct a weight-one potential whose ordinary Jacobian algebra
has nilpotent arrow ideal. Its relations move ascending arrows to lower
indices. This descent bounds surviving paths and eliminates positive-length
cyclic classes, giving the rigidity needed for mutation.

We work over $\C$ and write paths in the order in which they are traversed.
Thus $ab$ means first $a$, then $b$. This is opposite to the path
convention in \cite{DWZ}; passage to the opposite quiver preserves
rigidity and nondegeneracy. Put $T_k=k(k+1)/2$, and order the
vertices of the triangular chart of Definition~\ref{chart:triangular} as
$z_1,\ldots,z_{T_D}$, with gap roots
$\gamma_i=z_{i+1}-z_i$ for $1\leq i<T_D$.
The associated quiver $Q_D$ has one vertex for each gap root and
$\Omega(\gamma_i,\gamma_j)$ arrows from $i$ to $j$ when this number is
positive.  To describe it, we first compute the rightmost neighbor of each
chart vertex.  Write $h_D(t)$ for this neighbor's index, including the vertex
itself in the definition.

The anchor $d_k$ has index $T_k$, and $b_{j,k}$ has index
$T_k+k-j+1$. By the phase order, the level-$k$ neighbors of
$b_{j,k-1}$ are $d_k$ and the bridges $b_{\ell,k}$ with $\ell>j$,
ending at index $T_k+k-j$; the neighbors of $d_k$ end at $T_k+k$.
Thus
\begin{equation}
\label{pot:height}
 h_D(t)=
 \begin{cases}
   t+k,&T_{k-1}<t\leq T_k,\quad 1\leq k<D,\\
   T_D,&T_{D-1}<t\leq T_D.
 \end{cases}
\end{equation}
Here the final block $T_{D-1}<t\le T_D$ consists of the bridges preceding $d_D$ and the anchor
$d_D$ itself; all its vertices are mutually adjacent.  Put $m=T_D-1$, $r=T_{D-1}$ and $H_t=h_D(t)$ for $1\leq t\leq r$;
the numbers $H_1,\ldots,H_r$ are strictly increasing, $H_t>t$, and, for
$D\geq2$, $H_1=2$ and $H_r=m$.

\begin{proposition}
\label{pot:arrows}
For $D\geq2$, the arrows of $Q_D$ are exactly
\begin{equation}
\label{pot:arrow-list}
\begin{aligned}
 a_i&:i+1\longrightarrow i &&(1\leq i<m),\\
 b_t&:H_t\longrightarrow t &&(1\leq t\leq r),\\
 c_t&:t\longrightarrow H_{t+1} &&(1\leq t<r).
\end{aligned}
\end{equation}
Here the arrow labels $b_t$ are distinct from the chart-vertex labels
$b_{j,i}$. The arrows $a_1$ and $b_1$ are distinct parallel arrows.  There are no loops
or oriented two-cycles.  For $D=1$, the gap quiver is empty.
\end{proposition}

\begin{proof}
For any ordered unit interval graph with rightmost-neighbor
function $h$, the chart form satisfies
$\Omega(z_u,z_v)=-1$ when $u<v\leq h(u)$ and is zero when
$v>h(u)$.  For $i<j-1$, expansion of the two gap roots therefore gives
\begin{align*}
 \Omega(\gamma_i,\gamma_j)
 &=-\mathbf{1}_{j+1\leq h(i+1)}
   +\mathbf{1}_{j\leq h(i+1)}
   +\mathbf{1}_{j+1\leq h(i)}
   -\mathbf{1}_{j\leq h(i)}\\
 &=-\mathbf{1}_{h(i)=j}+\mathbf{1}_{h(i+1)=j}.
\end{align*}
For adjacent gaps the common chart vertex instead contributes zero.
When the graph is connected, consecutive vertices are adjacent, so
\begin{equation}
\label{pot:adjacent-pairing}
 \Omega(\gamma_i,\gamma_{i+1})
   =-2+\mathbf{1}_{h(i)\geq i+2}.
\end{equation}
The graph \eqref{pot:height} is connected because $h_D(t)>t$ for
$t<T_D$. Apply these identities to it.  Each strict increase from
$H_i$ to $H_{i+1}$ contributes, when the gap indices are nonadjacent,
the descending arrow $b_i$ and the ascending
arrow $c_i$, when their endpoints are gap indices.  At $i=r$, only $b_r$
remains, because $h_D(r+1)=m+1$ is not a gap index.  Beyond $r$ the heights
are constant.  The adjacent pairing supplies each $a_i$, with a second
arrow only when $h_D(i)=i+1$, which by \eqref{pot:height} occurs exactly at
$i=1$.  This is $b_1$.  The displayed list follows.  Its descending arrows
cannot oppose a $c_t$: a descending arrow ending at $t$ starts at $t+1$ or
$H_t$, whereas $c_t$ ends at $H_{t+1}>H_t$.  This also proves the assertions
about loops and two-cycles.
\end{proof}

For $v\geq w$, denote the descending backbone path by
\[
 A(v,w)=a_{v-1}a_{v-2}\cdots a_w,
 \qquad A(w,w)=e_w,
\]
where $e_w$ is the trivial path at $w$.  Consider the polynomial potential
\begin{equation}
\label{pot:potential}
 W_D=\sum_{t=1}^{r-1}
       c_t\bigl(A(H_{t+1},H_t)b_t-b_{t+1}a_t\bigr).
\end{equation}
The two paths inside each pair of parentheses have the same endpoints,
$H_{t+1}$ and $t$; the arrow $c_t$ closes both into cycles.  When $r\leq1$
the sum is empty and $W_D=0$.

A \emph{cut} meets each potential monomial in exactly one arrow;
assigning its arrows degree one and the others degree zero makes the
potential homogeneous of degree one \cite[Definition~3.1]{HI}.
Here the $c_t$ form a cut, whose deletion leaves only index-decreasing
arrows.

Let $J\subset\C Q_D$ be the arrow ideal,
$I_D=(\partial_\alpha W_D:\alpha\in(Q_D)_1)$ and
$\Lambda_D=\C Q_D/I_D$.
Here $\partial_\alpha$ is the cyclic derivative: for each occurrence of
$\alpha$ in a cyclic word, remove that occurrence and read the remaining
path starting just after it.  Both the path algebra and the ideal $I_D$
in this definition are ordinary, without completion.

An ideal containing a power of $J$ and contained in $J^2$ is called
\emph{ordinarily admissible}; both inclusions refer to the ordinary
path algebra. For the mutation argument we also need rigidity.  This means that the
completed Jacobian algebra has no positive-length cyclic classes: every
formal linear combination of positive-length cycles is cyclically
equivalent to an element of the completed Jacobian ideal.  A potential is
\emph{nondegenerate} if, after every finite sequence of mutations and
reduction, the resulting quiver has no oriented two-cycles. A quiver with
potential is \emph{reduced} when its potential has no quadratic part.

For example, at $D=3$ one has $m=5$, $r=3$, and
$(H_1,H_2,H_3)=(2,4,5)$.  Figure~\ref{pot:d3-quiver} shows its arrows.
The potential is
\[
 W_3=c_1(a_3a_2b_1-b_2a_1)
       +c_2(a_4b_2-b_3a_2).
\]
The exchanges in the proof below replace $c_2a_4$ by $a_1c_1$, while
$c_1a_3a_2$ and $c_1b_2$ vanish. The positive grading used below is
useful here: the potential contains both cubic and
quartic terms.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\small,
  >={Stealth[length=5pt,width=3.6pt]},
  every path/.style={line width=.5pt},
  anch/.style={circle,fill=black,inner sep=0pt,minimum size=5pt},
  brid/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=5pt},
  qv/.style={circle,draw,inner sep=1.5pt,minimum size=5.2mm},
  lab/.style={font=\footnotesize},
]
\def\xa{0}\def\xb{2.5}\def\xc{5}\def\xd{6.5}\def\xe{8.5}\def\xf{10}
\draw[black!35] (-0.35,0) -- (10.55,0) node[right,black!60,lab] {time};
\foreach \x/\t in {0/1,5/2,10/3}
  \draw[black!35] (\x,-0.07) -- (\x,0.07);
\foreach \u/\w in {\xa/\xb,\xb/\xc,\xb/\xd,\xc/\xd,\xc/\xe,\xd/\xe,\xd/\xf,\xe/\xf}
  \draw[black!70] (\u,0) to[out=62,in=118] (\w,0);
\node[anch] (z1) at (\xa,0) {}; \node[brid] (z2) at (\xb,0) {};
\node[anch] (z3) at (\xc,0) {}; \node[brid] (z4) at (\xd,0) {};
\node[brid] (z5) at (\xe,0) {}; \node[anch] (z6) at (\xf,0) {};
\foreach \x/\n in {\xa/d_1,\xb/b_{1,1},\xc/d_2,\xd/b_{2,2},\xe/b_{1,2},\xf/d_3}
  \node at (\x,-0.36) {$\n$};
\foreach \u/\w/\i in {\xa/\xb/1,\xb/\xc/2,\xc/\xd/3,\xd/\xe/4,\xe/\xf/5}{
  \draw[black!60] (\u+0.12,-0.72) -- (\u+0.12,-0.8) -- (\w-0.12,-0.8) -- (\w-0.12,-0.72);
  \node at ({(\u+\w)/2},-1.08) {$\gamma_{\i}$};}
\node[anchor=west] at (-0.9,0.75) {(a)\ $\Gamma_3$};
\def\y{-3.15}
\node[qv] (q1) at (1.25,\y) {$1$};
\node[qv] (q2) at (3.75,\y) {$2$};
\node[qv] (q3) at (5.75,\y) {$3$};
\node[qv] (q4) at (7.5,\y)  {$4$};
\node[qv] (q5) at (9.25,\y) {$5$};
\node[anchor=west] at (-0.9,\y+0.75) {(b)\ $Q_3$};
\draw[->] (q2) -- node[above=-1pt,lab] {$a_1$} (q1);
\draw[->] (q3) -- node[above=-1pt,lab] {$a_2$} (q2);
\draw[->] (q4) -- node[above=-1pt,lab] {$a_3$} (q3);
\draw[->] (q5) -- node[above=-1pt,lab] {$a_4$} (q4);
\draw[->] (q2) to[out=-150,in=-30,looseness=0.9] node[below=-1pt,lab] {$b_1$} (q1);
\draw[->] (q4) to[out=-150,in=-30,looseness=0.75] node[pos=0.78,below=-0.5pt,lab] {$b_2$} (q2);
\draw[->] (q5) to[out=-150,in=-30,looseness=1.15] node[pos=0.2,below=-0.5pt,lab] {$b_3$} (q3);
\draw[->,dashed] (q1) to[out=35,in=145,looseness=0.75] node[pos=0.3,above=-0.5pt,lab] {$c_1$} (q4);
\draw[->,dashed] (q2) to[out=35,in=145,looseness=1.0] node[pos=0.72,above=-0.5pt,lab] {$c_2$} (q5);
\end{tikzpicture}
\caption{The chart $\Gamma_3$ and its gap quiver $Q_3$.
In (a), filled vertices are anchors, open vertices are bridges, and edges
join times less than one unit apart; the phases satisfy
$\theta_{2,2}<\theta_{1,1}<\theta_{1,2}$. The gap
$\gamma_i=z_{i+1}-z_i$ corresponds to vertex $i$ directly below it in (b).
The arrows $a_i,b_t$ decrease the index, while the dashed arrows
$c_1,c_2$ form the cut; the two cycles through each $c_t$ give the two
terms of $W_3$. Arrow labels $b_t$ are distinct from chart vertices $b_{j,i}$}
\label{pot:d3-quiver}
\end{figure}

\begin{theorem}
\label{pot:main}
For every $D\geq1$, the polynomial potential $W_D$ has the cut just
described, is rigid, and is nondegenerate under quiver-with-potential
mutation.  Its ordinary Jacobian ideal satisfies
\begin{equation}
\label{pot:admissible}
 J^{\nu_D}\subseteq I_D\subseteq J^2,
 \qquad
 \nu_D=
 \begin{cases}
  1,&D=1,\\
  2,&D=2,\\
  (m-1)(rm-1)+1,&D\geq3.
 \end{cases}
\end{equation}
In particular, $\Lambda_D$ is finite-dimensional and agrees with the
completed Jacobian algebra of $(Q_D,W_D)$.
\end{theorem}

\begin{proof}
For $D=1$ there are no arrows.  For $D=2$ the quiver consists of the two
arrows $a_1,b_1:2\to1$ and $W_D=0$, so $J^2=0$.  These quivers have no
positive-length cycles and hence are rigid.  Nondegeneracy then follows
from the rigidity theorem cited at the end of the proof.  We assume
$D\geq3$ for the remaining argument.

We first obtain two kinds of path exchange from the cyclic derivatives.
Differentiating with respect to $b_t$ gives, in $\Lambda_D$,
\begin{equation}
\label{pot:rewrite-b}
 c_tA(H_{t+1},H_t)=
 \begin{cases}
  0,&t=1,\\
  a_{t-1}c_{t-1},&1<t<r.
 \end{cases}
\end{equation}
The last derivative gives $a_{r-1}c_{r-1}=0$, unused in the path bound.
For $1\leq i<r$, $a_i$ occurs in $-c_ib_{i+1}a_i$ and in a positive
term exactly when $H_s\leq i<H_{s+1}$. Strict increase of the heights
and $H_r=m>i$ give a unique such $s$ precisely when $i\geq H_1$.
Differentiation gives
\begin{equation}
\label{pot:rewrite-a}
 c_ib_{i+1}=
 \begin{cases}
  0,&i<H_1,\\
  A(i,H_s)b_sc_sA(H_{s+1},i+1),&H_s\leq i<H_{s+1}.
 \end{cases}
\end{equation}
In the second case $s<i$, since $s<H_s\leq i$.

Use \eqref{pot:rewrite-b} and \eqref{pot:rewrite-a} from left to right
to reduce paths.  Call a path irreducible if neither left-hand side
occurs in it.  Every nonzero replacement preserves the number of
$c$-arrows and strictly decreases the sum of their indices.  Hence this
process terminates, expressing each path as either zero or an
irreducible path with the same endpoints.  No uniqueness of the resulting
path is needed.

The irreducible paths have a simple restriction.  Immediately after
$c_t$, a path is at $H_{t+1}$.  Taking $b_{t+1}$ triggers
\eqref{pot:rewrite-a}.  If instead the path follows the backbone down
to $H_t$, it triggers \eqref{pot:rewrite-b}.  There is no other
$b$-arrow whose source lies strictly between $H_t$ and $H_{t+1}$.
Therefore, if an irreducible path has a next ascending arrow $c_j$,
that arrow must start before the backbone reaches $H_t$, and
\[
 H_t<j\leq H_{t+1}.
\]
In particular $j>t$.  The $c$-indices in an irreducible path are thus
strictly increasing.  There are at most $r-1$ such arrows, separated
by at most $r$ descending stretches.  Each descending stretch has at
most $m-1$ arrows, since its vertex indices strictly decrease.  Every
irreducible path consequently has length at most
\begin{equation}
\label{pot:length}
 (r-1)+r(m-1)=rm-1.
\end{equation}

The exchanges may change path length, so \eqref{pot:length} alone does
not yet give an ordinary arrow-ideal bound.  To obtain one, set
$\ell=m+1$ and give the arrows positive integral weights
\begin{equation}
\label{pot:weights}
 \operatorname{wt}(a_i)=1,\qquad
 \operatorname{wt}(b_t)=H_t-t,\qquad
 \operatorname{wt}(c_t)=\ell-(H_{t+1}-t).
\end{equation}
Each weight lies between $1$ and $m-1$.  For the last assertion, note
that $2\leq H_{t+1}-t\leq m-1$; the bounds for $a_i$ and $b_t$ are
immediate.  Both cycles in the $t$th summand of $W_D$ have weight
$\ell$, so all cyclic derivatives are homogeneous and the exchanges
preserve weight. By \eqref{pot:length}, every irreducible path has
weight at most $B=(m-1)(rm-1)$.
A path of ordinary length greater than $B$ has weight greater than
$B$.  Its terminating reduction therefore cannot be a nonzero
irreducible path, and it must be zero in $\Lambda_D$.  This proves
$J^{B+1}\subseteq I_D$.  Every cycle appearing in $W_D$ has length
at least three, giving $I_D\subseteq J^2$.

We next apply the same descent to cyclic words.  A positive-length
oriented cycle must contain a $c$-arrow, since the other arrows strictly
decrease the vertex index.  Choose an occurrence $c_t$ of largest index
in the cycle, and follow the cycle to its next $c$-arrow, whose index
is at most $t$.  The intervening descending path cannot remain above
$H_t>t$.  It therefore either begins with $b_{t+1}$ or follows the
backbone as far as $H_t$.  One of
\eqref{pot:rewrite-b}--\eqref{pot:rewrite-a} applies.  We may rotate
the cyclic word before making the replacement, so this argument also
applies when the relevant subpath crosses its chosen starting vertex.
Every nonzero replacement keeps the number of $c$-arrows and lowers
the sum of their indices.  Such replacements cannot continue
indefinitely; a nonzero terminal cyclic word would again admit a
replacement at a $c$-arrow of largest index.  Thus each cycle is
cyclically equivalent, modulo $I_D$, to zero.

Finally, \eqref{pot:admissible} identifies the ordinary and completed
Jacobian algebras.  Indeed, both are obtained from the finite-dimensional
truncation $\C Q_D/J^{\nu_D}$ by the same ideal of relations.
Consequently every formal cyclic series, modulo the completed Jacobian
ideal, is represented by a finite linear combination of cycles.  The
preceding paragraph makes each positive-length cyclic class zero.
This is rigidity in the sense of \cite[Definitions~6.7 and~6.10]{DWZ}.
The potential has no quadratic part and the quiver has no oriented
two-cycles, so
the reduced-QP criterion of
\cite[Proposition~8.1, Corollaries~6.11 and~8.2]{DWZ} implies that $(Q_D,W_D)$ is nondegenerate.
\end{proof}

\begin{corollary}
\label{pot:nilpotence}
Every finite-dimensional representation of the ordinary Jacobian algebra
$\Lambda_D$ is nilpotent: every path of length $\nu_D$ acts by zero.
For each dimension vector $\mathbf d=(d_1,\ldots,d_m)$, its
semisimplification as a $\Lambda_D$-module is
\[
 \bigoplus_{i=1}^m S_i^{\oplus d_i},
\]
where $S_i$ is the one-dimensional vertex-simple representation at $i$.
\end{corollary}

\begin{proof}
Equation~\eqref{pot:admissible} makes the image of $J$ nilpotent, with
semisimple quotient $\bigoplus_i\C e_i$. Thus the vertex simples are all
the simple modules; a composition series preserves each vertex dimension.
For $D=1$ the quiver is empty and the unique module is zero.
\end{proof}

\section{Projective BPS support and Lefschetz wall factors}
\label{geo:section}

For a fixed dimension vector and a stability generic at its slope,
BPS cohomology supplies a primitive graded contribution to the semistable
Donaldson--Thomas series. Our goal is to show that its weight character
is a finite nonnegative sum of the centered characters $[a]_v$, and then
to use these characters as wall multiplicities. Ordinary arrow-ideal
nilpotence makes the entire BPS support projective; weight-one homogeneity
gives the global purity and hard Lefschetz needed for the common center.
Integrality assembles these contributions into the wall series, and
Harder--Narasimhan factorization proves full-group consistency.

\subsection{The cohomology attached to a stability wall}

Let \(Q\) be a finite quiver without loops or oriented two-cycles, with
vertices indexed by a basis \(C\). Write \(C^+=\N C\), and identify a
dimension vector \(\mathbf d=(d_i)\) with \(\sum_i d_i i\in C^+\).
Representations are left representations: an arrow \(i\to j\) gives a
linear map \(V_i\to V_j\). Thus
\[
 \Omega(\mathbf d,\mathbf e)
 =\sum_{a:i\to j}(d_i e_j-e_i d_j).
\]
The ambient lattice \(L\) may contain directions outside \(\Z C\); these
do not change the moduli problem.

For a complex stability \(\zeta=(\zeta_i)\) with
\(\operatorname{Im}\zeta_i>0\), put
\[
 \mu_\zeta(\mathbf d)
 =-\frac{\operatorname{Re}\sum_i\zeta_i d_i}
          {\operatorname{Im}\sum_i\zeta_i d_i}.
\]
A representation is semistable if every nonzero proper subrepresentation
has slope at most its own, and stable if the inequality is strict. Following
\cite[Definition~3.1]{DM20}, we call \(\zeta\) \emph{generic at slope
\(\mu\)} if \(\Omega(\mathbf d,\mathbf e)=0\) whenever both dimension
vectors have slope \(\mu\). This condition does not require a dimension
vector to be primitive. A generic stability is generic at every slope.

For a polynomial potential \(W\), let \(I_W\) be the ordinary ideal
of cyclic derivatives, \(A=\C Q/I_W\), and
\(J=(\text{arrows})\subseteq\C Q\).
For a fixed \(\mathbf d\), denote the coarse moduli space of semistable
\(Q\)-representations without Jacobian relations by
\(X_{\mathbf d}=\mathcal M^{\zeta\text{-ss}}_{\mathbf d}(Q)\).
Taking the trace of the cyclic words in \(W\) defines a regular function
\(f_{\mathbf d}=\operatorname{Tr}(W):X_{\mathbf d}\to\mathbb A^1\).
The space \(X_{\mathbf d}\) can be singular. If it contains stable
representations, the stable locus is dense, and its intersection complex
is the correct replacement for the constant sheaf.

Page and equation locators for the geometric sources refer to the arXiv
versions specified in the bibliography. We use the perverse-exact
vanishing-cycle convention of
\cite[p.~4]{DMSS}. If \(\ell=\dim X_{\mathbf d}\), write
\(K_{\mathbf d}\) for the intersection complex whose restriction to the
smooth locus is \(\Q\), so that \(K_{\mathbf d}[\ell]\) is perverse.
Set
\[
 \IC^{\mathrm{vir}}_{X_{\mathbf d}}
 =\mathbb L^{-\ell/2}\otimes K_{\mathbf d},
 \qquad \mathbb L=H_c^*(\mathbb A^1,\Q).
\]
Here \(\mathbb L\) has cohomological degree and weight two, and its
standard monodromic square root has degree and monodromic weight one.
This is the normalization in \cite[pp.~19--20]{DM20}. We use the
half-Tate-linear convention: applying \(\phi_f^{\mathrm{mon}}\) to
\(\mathbb L^{a/2}\otimes K\) means
\(\mathbb L^{a/2}\otimes\phi_f^{\mathrm{mon}}K\), as in
\cite[\S2.1, p.~20; \S4.2, p.~37]{DM20}.

For \(\zeta\) generic at the slope of \(\mathbf d\), the BPS sheaf is
\begin{equation}
 \label{geo:bps-definition}
 \mathcal B_{\mathbf d}^{\zeta}=
 \begin{cases}
  \mathbb L^{-\ell/2}\otimes
       \phi^{\mathrm{mon}}_{f_{\mathbf d}}K_{\mathbf d},
       &X_{\mathbf d}^{\mathrm{st}}\ne\varnothing,\\
  0,&X_{\mathbf d}^{\mathrm{st}}=\varnothing.
 \end{cases}
\end{equation}
This is the definition at the beginning of \cite[\S4.2, p.~37]{DM20}.
In particular, it remains valid for nonprimitive \(\mathbf d\), where
strictly semistable points need not disappear. Write
\(B_{\mathbf d}^{\zeta}=H^*(X_{\mathbf d},\mathcal B_{\mathbf d}^{\zeta})\).
Verdier self-duality identifies this with the dual compactly supported
definition of BPS cohomology used in the absolute integrality theorem
\cite[Remarks~4.7--4.8]{DM20}.

\begin{example}
\label{geo:kronecker}
For \(D=2\), the gap quiver has two arrows \(2\to1\) and zero
potential. Its arrow ideal squares to zero. In dimension \((1,1)\),
take a King covector with \(\vartheta(1)=-\vartheta(2)>0\) and the
convention \(\vartheta(\text{subrepresentation})\ge0\). This is the
slope convention above for \(\zeta=\vartheta+i\beta\) with positive
\(\beta\), since the total slope is zero. A pair of
arrow maps is stable exactly when it is not \((0,0)\). The quotient
is \(\mathbb P^1\), and
\[
 B_{(1,1)}=\mathbb L^{-1/2}H^*(\mathbb P^1,\Q).
\]
Its centered character is \(v^{-1}+v=[2]_v\). The normalized cohomology occupies degrees \(-1\) and \(1\). Thus
an even-cohomology assumption after normalization would already exclude
this basic example.
\end{example}

The next lemma lets us apply ordinary vanishing-cycle hard Lefschetz
to the monodromic BPS cohomology; the half-Tate normalization will then
place its center at zero in Theorem~\ref{geo:main}.

\begin{lemma}[Global comparison of vanishing-cycle conventions]
\label{geo:monodromic-comparison}
Let \(g:Y\to\mathbb A^1\) be a proper morphism from an irreducible
quasiprojective variety, equivariant for a \(\C^*\)-action of weight
one on the target. Let \(K_Y\) be its unshifted intersection complex,
and let \(S\) be a projective union of connected components of
\(\supp\phi_gK_Y\). Write \(\iota\) for the ordinary embedding
of mixed Hodge structures into monodromic mixed Hodge structures. Then
\[
 H^j(S,\phi_g^{\mathrm{mon}}K_Y)
 \cong \iota H^j(S,\phi_gK_Y)
 \qquad(j\in\Z).
\]
The isomorphisms preserve degree and weights and commute with cup product
by the first Chern class of a line bundle on \(S\). The monodromy on
the ordinary cohomology on the right is trivial. These assertions include
the zero map \(g=0\).
\end{lemma}

\begin{proof}
The action identifies \(g^{-1}(\C^*)\) with
\(g^{-1}(1)\times\C^*\), including the equivariant intersection
complex. Thus the direct-image variations are constant over \(\C^*\).
The pure complex \(Rg_*K_Y\) has pure perverse cohomology modules
\(F_a={}^pH^a(Rg_*K_Y)\). Their strict-support decomposition gives
\[
 F_a\cong (U_a\otimes\Q_{\mathbb A^1}[1])\oplus i_{0,*}V_a,
 \qquad i_0:\{0\}\hookrightarrow\mathbb A^1,
\]
for ordinary pure Hodge structures \(U_a,V_a\). Indeed, the full-support
summands are the intermediate extensions of constant variations, and
the remaining summands are supported at zero. This is the decomposition
used in \cite[proof of Theorem~3.1]{DMSS}, specialized to trivial
monodromy over \(\C^*\).

Both vanishing-cycle conventions kill the full-support constant summands.
On the punctual summands, the perverse-exact functor \(\phi_0\) is
the identity, while \(\phi_0^{\mathrm{mon}}\) is the ordinary
embedding, by \cite[Example~2.11]{DM20}. Proper direct-image
compatibility, \cite[Proposition~2.13(2)]{DM20}, therefore gives
\[
 H^a(Y_0,\phi_g^{\mathrm{mon}}K_Y)
 \cong\iota V_a
 \cong\iota H^a(Y_0,\phi_gK_Y),
 \qquad Y_0=g^{-1}(0).
\]
The monodromy on these punctual contributions is the identity. If
\(g=0\), there are only punctual contributions, so the same argument
applies.

To pass to \(S\), take its open-and-closed support summand in each
global cohomology group. This remains in the ordinary image by full
faithfulness and exactness of
\(\iota\). Use the Hodge-valued exact functor
\[
 E_X=e_X^*\Theta_X[-1]:\operatorname{MMHM}(X)\longrightarrow
 \operatorname{MHM}(X)
\]
immediately preceding \cite[(28)]{DM20}. Here \(\Theta_X\) is the
inverse equivalence in (26), and \(e_X(x)=(x,1)\). It satisfies
\(E_X\iota_X\cong\mathrm{id}\); it is not merely the rational
realization \(\mathrm{rat}_XE_X=\mathrm{forg}^{\mathrm{mon}}_X\).
Using its exact derived extension, formula (29) gives
\(E_Y\phi_g^{\mathrm{mon}}K_Y\cong\phi_gK_Y\) in
\(D(\operatorname{MHM}(Y))\). Indeed, \((y,u)\mapsto(u\cdot y,u)\) transforms \(g/u\)
into the pullback of \(g\), preserves the equivariant intersection
complex, and fixes \(u=1\). Smooth pullback for vanishing cycles
therefore justifies the auxiliary-fiber restriction, including its shift.
This comparison is natural for the support projector. Proper base change
for \(S\to\mathrm{pt}\) identifies
\(E_{\mathrm{pt}}H^j(S,\phi_g^{\mathrm{mon}}K_Y)\) with
\(H^j(S,\phi_gK_Y)\) in mixed Hodge structures. Since the monodromic
object lies in the ordinary image, this proves the claimed isomorphism.
Cup product by a line bundle on \(S\) is represented by its pullback to
\(S\times\mathbb G_m\); restriction to \(u=1\) and proper pushforward
preserve its first Chern class and ordinary Tate twist. No extension of
the line bundle to \(Y\) is required.

This is a comparison of global cohomology. In general, forgetting a
monodromic structure need not preserve weights
\cite[Remark~2.8]{DM20}; here the decomposition proves that the
unnormalized global object lies in the ordinary image.
\end{proof}

\begin{theorem}[Proper-support criterion]
\label{geo:main}
Suppose that
\begin{equation}
 \label{geo:ordinary-assumptions}
 J^s\subseteq I_W\subseteq J^2
 \quad\text{for some }s\ge2,
\end{equation}
and that integral weights on the arrows make \(W\) homogeneous of weight
one, allowing \(W=0\). Then, for every stability \(\zeta\) generic at a slope \(\mu\) and
every nonzero dimension vector \(\mathbf d\) of that slope,
\(B_{\mathbf d}^{\zeta}\) is finite dimensional and pure, with hard
Lefschetz centered in degree zero. Its weight character
\[
 P_{\mathbf d}^{\zeta}(v)=\chi_{\mathrm{wt}}(B_{\mathbf d}^{\zeta})
\]
is a finite nonnegative integral combination of
\[
 [a]_v=v^{1-a}+v^{3-a}+\cdots+v^{a-1}\qquad(a\ge1).
\]
\end{theorem}

\begin{proof}
There is nothing to prove when the stable locus is empty. Otherwise fix
\(\mathbf d\) and retain the original slope-generic \(\zeta\) for the
definition and integrality theorem. To construct \(X_{\mathbf d}\) by
GIT, replace the real King covector
\(\operatorname{Re}\zeta+\mu\operatorname{Im}\zeta\) by a rational covector with the same signs, including vanishing, on every
subdimension vector \(0\le\mathbf e\le\mathbf d\). There are only
finitely many such vectors, so this follows by rational density in the
corresponding rational polyhedral cell. Stable and semistable loci in
dimension \(\mathbf d\) are unchanged. This replacement need not be
generic in other dimensions.

Set \(Z_{\mathbf d}=\mathcal M^{\zeta\text{-ss}}_{\mathbf d}(A)
\subseteq X_{\mathbf d}\). To show that this closed subspace contains
the \emph{whole} BPS support, observe that on the smooth representation
space the derivatives of \(\operatorname{Tr}(W)\) are exactly the matrix
equations \(\partial_aW=0\). Thus the vanishing-cycle complex on the
representation stack is supported on the stack of \(A\)-modules. The
weighted Euler identity also gives \(\operatorname{Tr}(W)=0\) on
this critical locus, as required by \cite[Assumption~2.14]{DM20}; for
\(W=0\) this is automatic. Its direct image under the semistable
Jordan--H\"older map \(p_{\mathbf d}^{\zeta}\), which sends a
semistable representation to its polystable representative of the same
slope, is supported on the closed GIT image \(Z_{\mathbf d}\).
The sheaf form of cohomological integrality,
\cite[Theorem~4.10, (61)]{DM20}, identifies its cohomology with
\[
 \Sym_{\oplus}\!\left(
 H^*(B\C^*)_{\mathrm{vir}}\otimes
 \bigoplus_{\mu_\zeta(\mathbf e)=\mu}
       \mathcal B_{\mathbf e}^{\zeta}\right).
\]
The summand of symmetric degree one contains
\(H^*(B\C^*)_{\mathrm{vir}}\otimes\mathcal B_{\mathbf d}^{\zeta}\).
Since the scalar factor is nonzero, it has the same support as the BPS
sheaf. This proves
\begin{equation}
 \label{geo:support}
 \supp\mathcal B_{\mathbf d}^{\zeta}\subseteq Z_{\mathbf d}.
\end{equation}
In particular, we have not identified a critical locus on the singular
coarse space with the relation locus; the support assertion comes from
the smooth stack and the integrality summand.

Let \(\bar J\) be the image of \(J\) in \(A\). The lower inclusion
in \eqref{geo:ordinary-assumptions} gives \(\bar J^s=0\), and the
upper inclusion gives \(A/\bar J\cong\C^{Q_0}\); the latter only needs \(I_W\subseteq J\); we retain the stronger
admissibility hypothesis used by the potential construction. Every simple \(A\)-module is therefore
a vertex simple. Consequently the ordinary Jordan--H\"older
semisimplification of every \(A\)-module of dimension \(\mathbf d\),
without a stability condition, is \(\bigoplus_i S_i^{d_i}\).
The affine quotient \(\mathcal M_{\mathbf d}(A)\) has a single
closed point, and the GIT morphism
\(Z_{\mathbf d}\to\mathcal M_{\mathbf d}(A)\) is projective, being
the relative Proj of the semi-invariant algebra.
Hence \((Z_{\mathbf d})_{\mathrm{red}}\) is projective. Nilpotence also
implies that every positive-length cycle has trace zero on every
\(A\)-module. Thus the support
\(S=\supp\mathcal B_{\mathbf d}^{\zeta}\) is projective and contained
in \(f_{\mathbf d}^{-1}(0)\). This is where an ordinary arrow-ideal
bound is essential; finiteness of a completed Jacobian algebra alone is
not the stated hypothesis.

The faithful realization in \cite[(28)--(29)]{DM20} identifies the
underlying perverse sheaf of \(\phi_f^{\mathrm{mon}}K\) with that
of the perverse-exact \(\phi_fK\). Since a half-Tate twist does not
change support, \(S=\supp\phi_{f_{\mathbf d}}K_{\mathbf d}\) as well.
When \(W=0\), it is homogeneous of weight one for any arrow weights;
then \(X_{\mathbf d}=Z_{\mathbf d}\) is projective and
\(\phi_0^{\mathrm{mon}}\) is the ordinary embedding
\cite[Example~2.11]{DM20}. The argument below includes this case.

The arrow weights define a \(\C^*\)-action preserving semistability,
and
\[
 f_{\mathbf d}(t\cdot x)=t f_{\mathbf d}(x).
\]
By Sumihiro's equivariant embedding theorem
\cite[Theorems~2.5 and~3.8]{Sumihiro}, in the formulation of
\cite[p.~1]{Brion}, the normal quasiprojective GIT quotient
\(X_{\mathbf d}\) admits an equivariant locally closed immersion into
a projective space. The closure of its image is an equivariant projective
compactification. Take the closure of
the graph of \(f_{\mathbf d}\) in its product with \(\mathbb A^1\).
The resulting map
\(\bar f:\bar X\to\mathbb A^1\) is proper and equivariant, and
\(X_{\mathbf d}\) is an invariant open subset of \(\bar X\). Use
the pure intersection complex \(K_{\bar X}\), whose restriction to
\(X_{\mathbf d}\) is \(K_{\mathbf d}\). This compactification may
be singular: \cite[Remark~3.4]{DMSS} explicitly permits the intersection
complex in this construction.

The weight-one trivialization used in
Lemma~\ref{geo:monodromic-comparison} applies to \(\bar f\).
The interior support \(S\) is an open and closed part of
the support of \(\phi_{\bar f}K_{\bar X}\): its intersection with
\(X_{\mathbf d}\) is exactly \(S\), and properness makes \(S\)
closed in \(\bar X\). The remaining support is in the boundary and
is disjoint from \(S\).

Lemma~\ref{geo:monodromic-comparison} identifies the unnormalized global
monodromic cohomology on \(S\) with the ordinary cohomology
\[
 V_{\mathbf d}=H^*(S,\phi_{f_{\mathbf d}}K_{\mathbf d}),
\]
whose monodromy is trivial. The weight-one vanishing of the nonunipotent
part is also the argument in \cite[proof of Corollary~3.2]{DMSS}.
We may therefore apply \cite[Theorem~2.1(c) and Theorem~2.3]{DMSS}
to obtain purity and hard Lefschetz on \(S\). More explicitly,
\(K_{\bar X}\) is pure of weight zero and
\(K_{\bar X}[\ell]\) is perverse. Therefore
\(H^j(S,\phi_{f_{\mathbf d}}K_{\mathbf d})\) has weight \(j\), and
cup product gives isomorphisms
\[
 H^{\ell-k}(S,\phi_{f_{\mathbf d}}K_{\mathbf d})
 \ \cong
 H^{\ell+k}(S,\phi_{f_{\mathbf d}}K_{\mathbf d})(k).
\]
After the virtual normalization,
\begin{equation}
 \label{geo:bps-comparison}
 B_{\mathbf d}^{\zeta}
 \cong\mathbb L^{-\ell/2}\otimes\iota V_{\mathbf d}.
\end{equation}
Tensoring with \(\mathbb L^{-\ell/2}\) decreases both degree and
monodromic weight by \(\ell\). Thus the Lefschetz isomorphisms become
\(H^{-k}(B_{\mathbf d}^{\zeta})\cong
H^k(B_{\mathbf d}^{\zeta})(k)\), proving the asserted center zero.
Purity here is a statement
about global cohomology; the vanishing-cycle sheaf itself need not be
pure, as emphasized in \cite[Remark~3.3]{DMSS}.

For an ordinary graded mixed Hodge structure \(V\), our character is
\begin{equation}
 \label{geo:weight-character}
 \chi_{\mathrm{wt}}(V)
 =\sum_{i,n}(-1)^i
   \dim\operatorname{Gr}_n^W H^i(V)\,(-v)^n.
\end{equation}
For pure \(V\), \(n=i\) and the signs cancel. Extend this character
multiplicatively to the tensor category generated by ordinary mixed
Hodge structures and \(\mathbb L^{1/2}\), with
\(\chi_{\mathrm{wt}}(\mathbb L^{1/2})=v\)
\cite[\S6.3.1, pp.~59--60]{DM}. Equation~\eqref{geo:bps-comparison}
places the BPS cohomology in this category and yields
\[
 P_{\mathbf d}^{\zeta}(v)
 =v^{-\ell}\sum_j\dim H^j(V_{\mathbf d})v^j.
\]
This statement does not
assert trivial monodromy after an odd half-Tate normalization. Finally,
the Lefschetz decomposition gives a finite-dimensional
\(\mathfrak{sl}_2\)-representation, and its irreducible characters
are precisely the polynomials \([a]_v\). This proves the conclusion.
\end{proof}

\subsection{Wall factors and one total cohomology series}

In Proposition~\ref{geo:diagram}, each wall carries the inverse of the
series \eqref{geo:semistable-series} of semistable cohomology on that wall.
We first fix conventions. On a commuting ray, use \(-v\) as the graded variable in the plethystic exponential:
\[
 \operatorname{Exp}_{-v,X}
 \left(\sum_{\mathbf d,k}a_{\mathbf d,k}(-v)^kX^{\mathbf d}\right)
 =\prod_{\mathbf d,k}
       \left(1-(-v)^kX^{\mathbf d}\right)^{-a_{\mathbf d,k}}.
\]
Set
\begin{equation}
 \label{geo:plethystic}
 \mathbb E(F)=\operatorname{Exp}_{-v,X}
      \left(F\frac{v}{1-v^2}\right).
\end{equation}
These are the conventions of \cite[\S\S2.4.2--2.4.3]{DM}. The scalar
factor in integrality has character
\begin{equation}
 \label{geo:bcstar}
 H^*(B\C^*)_{\mathrm{vir}}
 =\bigoplus_{j\ge0}\mathbb L^{j+1/2},
 \qquad
 \chi_{\mathrm{wt}}(H^*(B\C^*)_{\mathrm{vir}})
 =v+v^3+\cdots=\frac{v}{1-v^2}.
\end{equation}

A \emph{quantum wall diagram} records changes of these series as the real stability covector varies. Write
$\deg_C(\sum_{c\in C}d_cc)=\sum_{c\in C}d_c$. We pull diagrams back
from the root-lattice dual when $L$ has extra directions. A generic wall
point avoids intersections of distinct root hyperplanes, so its positive
zero-weight roots are collinear. A wall of root
$r\in C^+\setminus\{0\}$ is a cone in $r^\perp$, carrying an invertible
series whose nonconstant exponents are positive multiples of $r$.
Crossing from $\vartheta(r)>0$ to $\vartheta(r)<0$ acts by conjugation
by that series, $\Ad(g)(f)=gfg^{-1}$; the reverse crossing uses its inverse.
If a path crosses factors $g_1,\ldots,g_s$ in that order, its
path-ordered product is the full root series $g_s\cdots g_1$, whose
conjugation composes the crossing actions. The diagram is
\emph{consistent} when this product equals $1$ in the group of
root-completed series with constant term $1$ for every generic closed
path. This is an equality of series, including any central terms.
All products are interpreted at finite root order first: only finitely
many walls contribute at a fixed order. This convention also permits
several commuting factors on the same wall.

\begin{proposition}[The initial quantum diagram]
\label{geo:diagram}
Under the hypotheses of Theorem~\ref{geo:main}, there is a consistent
quantum diagram \(\mathfrak D_C\) with the following properties.
At a generic King wall \(\vartheta\), use semistability
\(\vartheta(V)=0\) and
\(\vartheta(U)\ge0\) for subrepresentations \(U\). For
\(\vartheta(\mathbf d)=0\), define
\(P_{\mathbf d}^{\vartheta}=P_{\mathbf d}^{\zeta}\), where
\(\zeta=\vartheta+\sqrt{-1}\,\boldsymbol\beta\) is generic and
\(\boldsymbol\beta\) has positive entries. Such a choice exists, as
shown below. The zero-slope stable and semistable loci are determined by
\(\vartheta\) alone, so this character is independent of
\(\boldsymbol\beta\). Its wall element is
\begin{equation}
 \label{geo:walls}
 F_\vartheta
 =\prod_{\substack{0\ne\mathbf d\in C^+\\
                    \vartheta(\mathbf d)=0}}
       \mathbb E\!\left(-P_{\mathbf d}^{\vartheta}(v)
                              X^{\mathbf d}\right),
\end{equation}
where every \(P_{\mathbf d}^{\vartheta}(v)\) is of Lefschetz type.
The product is commuting and locally finite in root degree. A nonzero
coefficient of degree \(\mathbf d\) in \(\log F_\vartheta\) requires
the existence of a \(\vartheta\)-semistable \(A\)-module of that
dimension. On the one-vertex face generated by \(p\in C\), the
wall element is
\begin{equation}
 \label{geo:simple-unit}
 D_p=\mathbb E(-X^p)
     =\prod_{j\ge0}(1+v^{-1-2j}X^p),
\end{equation}
where the last expression uses expansion in \(v^{-1}\).
\end{proposition}

\begin{proof}
First let \(\zeta\) be generic at every slope. The absolute integrality
isomorphism \cite[Theorem~4.10, (62)]{DM20} expresses the critical
cohomology of the semistable stack at slope \(\mu\) as
\[
 \Sym\!\left(H^*(B\C^*)_{\mathrm{vir}}\otimes
       \bigoplus_{\mu_\zeta(\mathbf d)=\mu}
                   B_{\mathbf d}^{\zeta}\right).
\]
By \eqref{geo:bps-comparison}, the BPS factors and their tensor products,
half-Tate twists and super-symmetric powers lie in the character's domain.
Equations~\eqref{geo:plethystic}--\eqref{geo:bcstar} therefore give
\begin{equation}
 \label{geo:semistable-series}
 \mathcal A_\mu^{\zeta}
 =\prod_{\mu_\zeta(\mathbf d)=\mu}
       \mathbb E\!\left(P_{\mathbf d}^{\zeta}(v)X^{\mathbf d}\right).
\end{equation}
The symmetric power here includes the Koszul signs. They are already
encoded by \(\operatorname{Exp}_{-v,X}\), so there is no additional
dimension-vector parity sign in this formula. The compatibility of the
alternative symmetry convention with the underlying graded objects is
\cite[Proposition~6.2]{DM20}.

To obtain consistency, we use a single cohomology object. Let
\(\mathcal H_W\) be the dimension-graded dual compactly supported
critical cohomology of the stack of all free \(Q\)-representations,
with its virtual normalization. The cohomological Harder--Narasimhan
theorem \cite[Theorem~4.12, (65)--(68), and Corollary~4.13]{DM20}
identifies it, for every generic \(\zeta\), with the ordered twisted
tensor product of the semistable cohomology objects. One such
factorization already places \(\mathcal H_W\) in the same tensor
category as the factors. Consequently its character
\(\mathcal A=\chi_{\mathrm{wt}}(\mathcal H_W)\) exists in the
dimension-completed quantum torus.

The twist in \cite[(48)]{DM20} is
\(\mathbb L^{\langle\mathbf e,\mathbf d\rangle/2}\), where
\(\langle\mathbf e,\mathbf d\rangle
 =\chi_Q(\mathbf e,\mathbf d)-\chi_Q(\mathbf d,\mathbf e)
 =\Omega(\mathbf d,\mathbf e)\).
Its character is exactly the multiplier
\(v^{\Omega(\mathbf d,\mathbf e)}\) in
\(X^{\mathbf d}X^{\mathbf e}\). Taking characters of the
Harder--Narasimhan isomorphisms therefore gives, for this \emph{same}
series \(\mathcal A\),
\begin{equation}
 \label{geo:hn-series}
 \mathcal A=\prod_{\mu:\,\infty\to-\infty}
                     \mathcal A_\mu^{\zeta}.
\end{equation}
For completeness, a generic King wall can be included in such a generic
complex stability without changing its zero-slope category. Keep its
real part \(\vartheta\) and choose positive imaginary parts
\(\boldsymbol\beta\). For noncollinear nonzero dimension vectors
\(\mathbf d,\mathbf e\), the equality of slopes is the linear
condition
\[
 \vartheta(\mathbf d)\,\boldsymbol\beta(\mathbf e)
 -\vartheta(\mathbf e)\,\boldsymbol\beta(\mathbf d)=0.
\]
It is a proper hyperplane in \(\boldsymbol\beta\) unless both
King weights vanish. At a generic wall, the positive dimension vectors
of weight zero lie on one ray. Avoiding the countably many proper
hyperplanes thus gives a generic stability
\(\zeta=\vartheta+\sqrt{-1}\,\boldsymbol\beta\), with precisely
the prescribed semistable category at slope zero.

Group the factors of \eqref{geo:hn-series} according to the sign of
\(\vartheta\). Since slope is the negative ratio of real to imaginary
part, this gives
\[
 \mathcal A=\mathcal A_-(\vartheta)
             \mathcal A_0(\vartheta)
             \mathcal A_+(\vartheta).
\]
This negative, zero and positive factorization also exists uniquely
algebraically for any series with constant term one. Indeed, after
truncation in root degree, recover the factors successively by degree:
the coefficient of each as-yet undetermined monomial belongs to exactly
one of the three factors, according to the sign of its King weight.
Products of already determined lower-degree coefficients account for
all other contributions in that degree. Hence, through root degree
\(N\), the factors depend only on the signs, including zero, of
\(\vartheta(\mathbf d)\) for \(\deg_C\mathbf d\le N\).
These finitely many rational hyperplanes cut the space into rational
polyhedral cells. The factors are constant on each cell, so the walls
can be subdivided into finitely many rational polyhedral cones at each
root order. Their values may be computed at fully generic points of
the corresponding codimension-one cells. The middle factor there is
\eqref{geo:semistable-series} at slope zero. Define the wall element
to be its inverse. This is the reversal convention of
\cite[Corollary~2.10 and \S7.1]{DM} and yields
\eqref{geo:walls}.

Here is a direct consistency check. Work modulo roots above a fixed
degree, so that only finitely many walls occur. The factor
\(\mathcal A_-(\vartheta)\) is constant inside each chamber. On a
positive-to-negative crossing of a single generic wall, its new value is
its old value multiplied on the right by \(\mathcal A_0\).
The associated transition is therefore
\(\mathcal A_0^{-1}=
\mathcal A_-(\vartheta_{\mathrm{new}})^{-1}
\mathcal A_-(\vartheta_{\mathrm{old}})\).
Along a path from \(\vartheta_1\) to \(\vartheta_2\), the
full ordered product of transition series is
\[
 \mathcal A_-(\vartheta_2)^{-1}
 \mathcal A_-(\vartheta_1).
\]
These expressions telescope to the series \(1\) around a loop, before
taking conjugation actions. Passing to all root degrees proves
consistency in the full root group.

If a BPS factor of degree \(\mathbf d\) is nonzero, its support
contains a semistable \(A\)-module of dimension \(\mathbf d\), by
\eqref{geo:support}. Higher terms in its dilogarithm have dimensions
\(k\mathbf d\), and direct sums supply semistable modules of those
dimensions. Sums of dimensions at a fixed slope are also realized by
direct sums. This proves the asserted support statement, including for
the logarithm. On a one-vertex face there are no arrows and the only
nonzero BPS contribution is the one-dimensional simple, with character
one. Thus its inverse semistable factor is \(\mathbb E(-X^p)\).

So far the scalar series have been expanded at \(v=0\), where
\eqref{geo:bcstar} is the geometric series. Each fixed root-degree
coefficient of \eqref{geo:semistable-series} is a rational function of
\(v\): only finitely many BPS Laurent polynomials occur, and the
plethystic exponential in that degree uses only finitely many Adams
operations on \(v/(1-v^2)\). Hence the identities obtained in
\(\Q((v))\) are identities in \(\Q(v)\), which re-expand
injectively in \(\Q((v^{-1}))\). In particular,
\cite[(19) and (26)]{DM} gives
\[
 \mathbb E(-X^p)
 =\prod_{j\ge0}(1+v^{2j+1}X^p)^{-1}
 =\prod_{j\ge0}(1+v^{-2j-1}X^p),
\]
where the two products denote the expansions at zero and infinity of
the same rational coefficients. This proves \eqref{geo:simple-unit}.
The change affects the scalar expansion only; the completion in
\(C^+\) has not changed.
\end{proof}

The polynomial cut potential of Theorem~\ref{pot:main} has weight one
when cut arrows have weight one and all other arrows have weight zero.
The ordinary ideal bound \eqref{pot:admissible} verifies
\eqref{geo:ordinary-assumptions} with \(s=\max\{2,\nu_D\}\),
including \(D=1\), where \(J=0\), and the zero potentials for
\(D\le2\). Thus every triangular gap chart has
the initial diagram of Proposition~\ref{geo:diagram}, with
Lefschetz wall factors and the degreewise semistability support used in
the next section. No assertion that every later formal mutant has a
polynomial homogeneous potential is needed here.

\section{Mutation of stability sections}
\label{mut:section}

Triangular-chart changes mutate the quiver of Proposition~\ref{geo:diagram}.
A mutant potential may be formal, and mutation reverses a completion
ray: the expansions of $(1-Z)^{-1}$ at zero and infinity have disjoint
supports. We therefore transport the original diagram. Hall mutation
supplies its support without integrating a formal potential; a
semistability bound makes each fiber away from the mutation vertex finite,
so rational chart changes identify actual coefficients.

The finite-fiber comparison, mutation formulas and incoming-coordinate
recursion adapt \cite[\S4]{OAI}. At each mutation we retain full-group
consistency, Hall support, all simple wall factors, local finiteness in the
current cone, and the Lefschetz multiplicities. These are the induction
invariants proved below. Theorem~\ref{mut:lefschetz}, at the end of the
section, does not use mutation: it proves Lefschetz-type coefficients for
incoming-normalized sections of a diagram with Lefschetz wall factors.

\subsection{Conventions and the support bound}

Let $L$ be the ambient lattice, let $\Omega$ be its integral alternating
form, and let $C$ be the gap basis, regarded as part of a basis of $L$.
Put $C^+=\sum_{c\in C}\N c$ and $K=\Q((v^{-1}))$, and write
$[t]_+=\max(t,0)$.  We use centered
monomials, so that
\[
 X^aX^b=v^{\Omega(a,b)}X^{a+b},
 \qquad V(a)=\Omega(-,a)\in L_{\mathbb R}^*.
\]
The full positive root group is
\[
 G_C=1+\prod_{r\in C^+\setminus\{0\}}KX^r,
\]
with multiplication and inversion defined by root degree.  Throughout,
consistency means that every closed-path product is $1$ in this group,
including its central root degrees, as in Proposition~\ref{geo:diagram}.

For the transport proof, choose once the faithful ambient enlargement
\[
 \widetilde L=L\oplus L^*,\qquad
 \widetilde\Omega((a,f),(b,g))=\Omega(a,b)+g(a)-f(b).
\]
The form is nondegenerate: pairing with all $(0,g)$ first forces $a=0$,
and then pairing with all $(b,0)$ forces $f=0$.  All roots remain in $L$,
so their multiplication, wall elements and full-group identities are
unchanged.  Pull diagrams back along restriction of covectors and perform
the consistency comparison on this enlarged torus.  Full-group
consistency therefore implies action consistency there before transport.
The same enlargement is used at every mutation; the formulas below apply
to it with $\widetilde\Omega$ in place of $\Omega$.  This device also
appears in \cite[\S4.1]{OAI}.

All diagrams in this section are conical: a wall of root $r$ has support
in a cone contained in $r^\perp$.  They are locally finite at every
bounded root order, as are the stability diagrams and their transports.
All completions are by positive root degree, unless a different
completion is explicitly specified.  A \emph{section} assigns an
element of the completed quantum torus to each generic covector, with
values related by the diagram's path-ordered products.  Its support is
contained in a finite union of translates of $C^+$.  Consistency makes a
section uniquely determined by its value in any one chamber.

Whenever Hall support is used, the current formal quiver with potential
is reduced and its quiver has no loops or oriented two-cycles.  We draw
$[\Omega(c,d)]_+$ arrows $c\longrightarrow d$ on the current basis $C$,
and representations have linear maps in these displayed directions.
Our real stability covector is $\vartheta$, with the convention
\begin{equation}
 \vartheta(\dim E)=0,
 \qquad \vartheta(\dim F)\geq0
 \quad\text{for every subrepresentation }F\subset E.
 \label{mut:stability-sign}
\end{equation}
To compare with Davison--Mandel, take their quiver to be the opposite
quiver and use their right modules.  Their skew Euler form is then
$B_Q=\Omega$, and their real King parameter is $-\vartheta$; see
\cite[\S6.1 and \S7.1]{DM}.  These choices explain both signs and do not
alter the represented category.

A crossing from $\vartheta(r)>0$ to $\vartheta(r)<0$ acts by
$\Ad(g_r)$.  In particular, the simple factor is
\begin{equation}
 D_p=\mathbb E(-X^p)
     =\prod_{j\geq0}(1+v^{-1-2j}X^p),
 \qquad
 \log D_p=\sum_{j\geq1}
       \frac{(-1)^{j-1}X^{jp}}{j(v^j-v^{-j})}.
 \label{mut:simple-factor}
\end{equation}
Here $\mathbb E$ is the plethystic exponential used in
\eqref{geo:walls}.  Thus $D_p$ is the function $\Psi_v$ of
\cite[(26)]{DM}; the inversion of the integrated semistable factor in
\cite[Corollary~2.10 and \S7.1, (94)]{DM} gives precisely the crossing
convention above.

We call a quantum diagram \emph{Hall-supported} if, at every generic
wall point, each root occurring in its wall element is the dimension
vector of a semistable representation of the current formal Jacobi
algebra.  Equivalently, it is enough that the occurring roots are sums
of such dimension vectors: their direct sums are again semistable of
weight zero.  This is a condition on individual root coefficients, not
just on the union of the supporting hyperplanes.  It passes to inverse
wall elements and logarithms.  Proposition~\ref{geo:diagram} supplies
this condition for the initial diagram.  The ordinary admissibility of
the initial potential identifies its finite-dimensional modules with the
nilpotent category of the completed Jacobi algebra.

Fix a vertex $p\in C$ and write
\[
 \alpha_c=\Omega(p,c),\qquad
 r=kp+u,\qquad u=\sum_{c\ne p}u_cc.
\]
For $\sigma\in\{+1,-1\}$, set
\begin{equation}
 M_\sigma(u)=\sum_{c\ne p}[-\sigma\alpha_c]_+u_c.
 \label{mut:M}
\end{equation}
This is the fiber bound of \cite[Lemma~4.6, (4.16)--(4.17)]{OAI}.
Here we obtain it directly from semistability, so it applies to
Hall-supported diagrams without a prescription of their incoming walls.

\begin{lemma}[Semistability bound]
\label{mut:fiber}
For the current reduced quiver with potential and its loop-free,
two-acyclic quiver, suppose $\operatorname{sign}\vartheta(p)=\sigma$.
Every root
$r=kp+u$ in a Hall-supported wall element, its inverse, or its logarithm
satisfies
\begin{equation}
 0\leq k\leq M_\sigma(u).
 \label{mut:fiber-bound}
\end{equation}
In particular, a nonzero such root has $u\ne0$.
\end{lemma}

\begin{proof}
Suppose first that $\vartheta(p)>0$ and that $E$ is semistable.
Every quotient of $E$ has nonpositive weight by
\eqref{mut:stability-sign}.  Consequently $E$ has no quotient isomorphic
to the simple $S_p$.  The aggregate incoming-arrow map
\[
 \bigoplus_{c\longrightarrow p}E_c\longrightarrow E_p
\]
is therefore surjective.  Otherwise a nonzero one-dimensional quotient
of its cokernel would define a quotient $S_p$.  Taking dimensions gives
$\dim E_p\leq\sum_{c\ne p}[-\alpha_c]_+\dim E_c$.

If $\vartheta(p)<0$, semistability excludes $S_p$ as a subobject.
The aggregate outgoing-arrow map
\[
 E_p\longrightarrow\bigoplus_{p\longrightarrow c}E_c
\]
is injective, since any nonzero vector in its kernel spans such a
subobject.  Hence
$\dim E_p\leq\sum_{c\ne p}[\alpha_c]_+\dim E_c$.
These are the two inequalities in \eqref{mut:fiber-bound}.
Their solution sets are additive monoids.  Products, inverse series,
and logarithms only add supported roots, so the same bounds apply to
their exponents.
\end{proof}

The argument uses neither relations in the Jacobi algebra nor a
description of the incoming walls.  At a generic point of $p^\perp$,
the only roots of weight zero are multiples of $p$.  Since the quiver
has no loop at $p$, the corresponding representations are vector
spaces supported at that vertex.  The initial diagram has factor $D_p$
there.  The transport below will preserve this normalization for every
new simple root.

\subsection{A common algebra for the two completions}

We use the mutation formulas and common rational algebra of
\cite[(4.13)--(4.15), (4.18) and (4.22)]{OAI}, with support now supplied
by Lemma~\ref{mut:fiber}.  Define the mutated basis and a transvection by
\begin{equation}
 p'=-p,\qquad c'=c+[-\alpha_c]_+p\quad(c\ne p),
 \qquad S(a)=a-\Omega(p,a)p.
 \label{mut:basis}
\end{equation}
Both $S$ and the identity preserve $\Omega$.  Set $L_+=1$, $L_-=S$,
and define the piecewise linear change of covectors by
\begin{equation}
 T(\vartheta)=
 \begin{cases}
  \vartheta,&\vartheta(p)\geq0,\\
  \vartheta\circ S^{-1},&\vartheta(p)\leq0.
 \end{cases}
 \label{mut:covector-map}
\end{equation}
The two formulas agree on $p^\perp$.  For a root on the side $\sigma$,
one computes
\begin{equation}
 L_\sigma(kp+u)
 =\sum_{c\ne p}u_cc'+(M_\sigma(u)-k)p'.
 \label{mut:root-map}
\end{equation}
Lemma~\ref{mut:fiber} therefore puts each transported root in
$(C')^+$.  This assertion also controls the topology.  With
$B=\max_{c\ne p}|\alpha_c|$ (and $B=0$ if there is no such $c$), a
supported root whose new degree is at most $d$ satisfies
\begin{equation}
 |u|\leq d,\qquad k\leq B|u|,
 \qquad \deg_C(kp+u)\leq(B+1)d.
 \label{mut:degree-bound}
\end{equation}
Thus a finite order in the new completion requires only a finite order
of old data.  The same argument applies to the inverse change.

For the comparison across $p^\perp$, choose a complement
$L=\Z p\oplus L_0$ containing $C\setminus\{p\}$, and put $Z=X^p$.
Consider series completed in the monoid generated by
$C\setminus\{p\}$, with coefficients rational in $Z$.  Their
multiplication is determined by
\begin{equation}
 X^\ell f(Z)
 =f\bigl(v^{-2\Omega(p,\ell)}Z\bigr)X^\ell,
 \qquad \ell\in L_0,\quad f\in K(Z).
 \label{mut:rational-algebra}
\end{equation}
For sections we allow a finite union of translates of this monoid.
Write $\mathcal R$ for this rational algebra, and let $\mathcal R_0$
and $\mathcal R_\infty$ be obtained by allowing coefficients in
$K((Z))$ and $K((Z^{-1}))$, respectively.  Expansion gives injective
algebra homomorphisms
\[
 \iota_0:\mathcal R\longrightarrow\mathcal R_0,
 \qquad \iota_\infty:\mathcal R\longrightarrow\mathcal R_\infty;
\]
the commutation rule \eqref{mut:rational-algebra} is compatible with both.
The old cone completion embeds in $\mathcal R_0$.  The new one embeds
in $\mathcal R_\infty$: at fixed non-$p$ degree, a nonnegative
$p'=-p$ coordinate bounds the powers of $Z$ above, and replacing $c$
by $c'$ changes a fiber only by a Laurent monomial and a power of $v$.
These statements also hold for a finite union of support translates.
The two expansions are thus kept distinct.

For a wall off $p^\perp$, Lemma~\ref{mut:fiber} bounds the exponent of
$Z$ at each fixed non-$p$ degree $u$.  That coefficient is a polynomial
in $Z$, and after a linear change $L_\sigma$ it is a Laurent
polynomial.  The inverse wall element has the same property: at a fixed
$u$ only finitely many decompositions into nonzero non-$p$ degrees can
occur.  Conjugation by $D_p$ or $D_p^{-1}$ also acts in
\eqref{mut:rational-algebra}, since its action on each monomial is
multiplication by a finite product or quotient of factors $1+v^aZ$.
All operations needed for transport are consequently defined there.
The same construction applies on $\widetilde L$, taking the added dual
directions in the complement of $\Z p$.  The extended transvection
$a\mapsto a-\widetilde\Omega(p,a)p$ preserves the non-$p$ degree,
and pure conjugation is still rational since
$\widetilde\Omega(p,a)$ is integral for every ambient exponent.

Full-group consistency implies the old action identities in this rational
algebra, including on the enlarged torus.  To see this, apply a path
operator to one monomial.  At a fixed non-$p$ degree the fiber bound,
together with local finiteness in old root degree, leaves only finitely
many off-cut factors.  Pure conjugations are the finite rational ratios
just described.  Their $\iota_0$ expansions agree with the old completed
actions.  Old full-group identities hold to every root order, so every
coefficient of the expanded rational difference vanishes.  Injectivity
of $\iota_0$ makes the rational difference zero.

The transition across the cut is the identity of rational operators in
\cite[(4.21)]{OAI}:
\begin{equation}
 S\circ\Ad(D_p)=\Ad(D_{-p})^{-1}.
 \label{mut:cut-identity}
\end{equation}
Here $S(X^a)=X^{S(a)}$ and $D_{-p}=\mathbb E(-X^{-p})$. We recall its symmetric-alphabet proof, using
\cite[(4.8)]{OAI}.  Let $t=\Omega(p,a)\geq0$.
The coefficient of $X^{a+jp}$ in $\Ad(D_p)X^a$ is
\begin{equation}
 e_j(v^{1-t},v^{3-t},\ldots,v^{t-1}),
 \qquad 0\leq j\leq t,
 \label{mut:cut-binomial}
\end{equation}
Here $e_j$ is the elementary symmetric polynomial.  The alphabet is
invariant under inversion and has product one, so $e_j=e_{t-j}$.
Since $S(a+jp)=a-(t-j)p$, this proves \eqref{mut:cut-identity}.
For $t<0$, apply it to $X^{-a}$ and invert; multiplicativity extends
it to the common rational algebra.

\subsection{Transport of the quantum diagram}

\begin{theorem}[Hall-supported quantum transport]
\label{mut:transport}
Let a reduced nondegenerate formal quiver with potential have the
loop-free, two-acyclic quiver specified by $\Omega$ on $C$.
Let $\mathfrak D$ be a Hall-supported quantum diagram consistent in
the full root group $G_C$, whose generic simple factors are $D_c$,
$c\in C$.  Split its walls at
$p^\perp$, transport each off-cut piece by $T$ on covectors and
$L_\sigma$ on exponents, and replace the pure cut factor by $D_{-p}$.
The resulting diagram $\mathfrak D'$ is consistent in the full root
group $G_{C'}$.  It is Hall-supported for the formal mutated potential,
and its generic simple factors are $D_{c'}$, $c'\in C'$.

This construction can therefore be iterated along every finite mutation
sequence.  If the wall BPS polynomials of $\mathfrak D$ are Lefschetz,
then the transported wall polynomials have the same property.
\end{theorem}

\begin{proof}
Equations~\eqref{mut:root-map} and \eqref{mut:degree-bound} show that the
transported diagram is positive and locally finite in the new root
degree.  Work on the faithful enlargement chosen above and perform
the action comparison in \eqref{mut:rational-algebra}.  An off-cut path
operator changes by
$L_\sigma(-)L_\sigma^{-1}$.  At an old positive-to-negative crossing
of the cut, the corresponding new crossing is negative-to-positive
for the root $-p$; the required identity is exactly
\eqref{mut:cut-identity}.  Consequently, for any generic path $\gamma$
with endpoints off the cut, the path operators satisfy
\[
 \Ad(\mathfrak p'_{T\gamma})
 =L_{\mathrm{end}}\,\Ad(\mathfrak p_\gamma)\,
 L_{\mathrm{start}}^{-1}.
\]
For a loop the right side is the identity by old full-group consistency.
Apply $\iota_\infty$ to this rational operator identity.  Every off-cut
factor has its finite Laurent-fiber formula, and pure conjugations by
$D_{-p}^{\pm1}$ expand as their rational ratios at $Z^{-1}=0$.
The fiber bound and local finiteness leave finitely many relevant factors
in each fiber; \eqref{mut:root-map} and \eqref{mut:degree-bound} identify
their expansion with the new cone completion.  Hence the new loop acts
as the identity there.

This action is faithful on the full positive root group.  Indeed, if
$g=1+\sum_{r\ne0}g_rX^r$ commutes with every ambient monomial $X^a$,
then
\[
 g_r\bigl(v^{\widetilde\Omega(r,a)}
             -v^{-\widetilde\Omega(r,a)}\bigr)=0.
\]
For each $r\ne0$, some $a\in\widetilde L$ has nonzero pairing with $r$.
The parenthesized scalar is nonzero in $K$, so $g_r=0$.  Thus the new
loop product is $1$ in $G_{C'}$, including all central root degrees
of the original torus.

For support, use the equivalences of semistable subcategories in
\cite[Propositions~4.15--4.16, Theorem~4.17 and
Corollary~4.18]{Mou}; all locators refer to arXiv version~1.
That construction uses the completed Jacobi algebra and a formal
potential \cite[\S3.3.1]{Mou}.  The dimension-vector identifications are
\cite[Theorem~4.9(v)]{Mou}.  The Hall version of the piecewise formula
is stated in the discussion preceding \cite[Theorem~4.22]{Mou}; here
only the semistable-category equivalences are needed.
With convention~\eqref{mut:stability-sign}, the two dimension-vector
maps are \eqref{mut:root-map}.  The coordinates $M_\sigma(u)-k$
are respectively the dimensions obtained from the surjective incoming
map or the injective outgoing map in Lemma~\ref{mut:fiber}.
Hence every transported supported root remains the dimension vector
of a semistable object of the formal mutant.  On the cut, the inserted
factor is supported at its new vertex-simple.  This proves Hall support
without applying a quantum integration theorem to the mutant.

It remains to establish all simple normalizations for the next
mutation.  The factor for $p'=-p$ was prescribed.  Let $c\ne p$ and
put $\alpha=\Omega(p,c)$.  If $\alpha>0$, a generic point of
$c^\perp$ sufficiently close to $V(c)$ is on the positive side of
the cut.  Its old factor is $D_c$, and $L_+c=c=c'$.  If $\alpha<0$,
use the negative side; then $L_-c=c-\alpha p=c'$.  Since $L_\sigma$
preserves $\Omega$, it sends the corresponding incoming direction to
$V(c')$.  Invertibility ensures that no root not parallel to $c$ can
become parallel to $c'$.  If $\alpha=0$, take a small generic
displacement within $c^\perp$ and off $p^\perp$; both linear pieces
fix $c=c'$.  Thus in each case a generic portion of $(c')^\perp$
has factor $D_{c'}$.

To extend this value over the generic hyperplane, let $g'$ be the
path-ordered product from an all-positive chamber to an all-negative
chamber of the new diagram. Full consistency makes it independent of
the chosen generic path. Recall the
standard reconstruction of wall elements by the positive, zero and
negative factorization of $g'$ at a covector
\cite[Lemma~2.1, Theorem~2.14 and Proposition~2.18]{Mou}.
Project the positive root algebra to the extremal
face $\N c'$, killing every root having another nonzero simple
coordinate.  This is an algebra homomorphism because the positive
cone is free, and it commutes with the three factors by uniqueness.
When $\vartheta(c')=0$, the projected positive and negative factors are
$1$, so the projected zero factor is the projection of $g'$ itself.
The pure $c'$ part of the wall element is therefore
independent of $\vartheta$ on $(c')^\perp$.  At a generic point of
that hyperplane it is the whole wall element.  Its value is the
$D_{c'}$ already found locally.

The new diagram now has full-group consistency, Hall support, every
simple normalization, and local finiteness in the new cone.  These are
the induction hypotheses for the next application of Lemma~\ref{mut:fiber}
and the construction.  Finally,
off-cut transport changes the exponents of the BPS factors without
changing their Laurent-polynomial multiplicities.  The inserted simple
factor has multiplicity $1$.  This proves the assertion about
Lefschetz wall polynomials.

Every transported root remains in the original lattice $L$, and each
extended transvection restricts to the stated map on $L$.  Covector
transport commutes with restriction to $L_{\mathbb R}^*$, so the enlarged
diagram is the pullback of the original one.  Its wall actions preserve
the original completed torus.  Sections whose initial values lie there
therefore restrict to the original diagram and torus as well.
\end{proof}

The quantum diagram in this theorem is defined by transport.  We do not
identify it with a separately integrated refined diagram of a formal
potential.  In particular, the polynomial-potential hypothesis in
\cite[Theorem~4.21]{Mou} is not invoked.  Nor does the proof require the
stability diagram to equal a cluster diagram or to have only simple
incoming walls.  This is why we adapt the comparison of \cite{OAI}
rather than identify its prescribed wall system with the present one;
stability and cluster diagrams need not agree in general
\cite[Remark~4.12]{DM}.

\subsection{Incoming coordinates and polynomial covariance}
\label{mut:incoming-foundations}

We use the incoming coordinates and normalization of
\cite[(4.9)--(4.11)]{OAI}.  For a section $F$, define its \emph{incoming
coefficient} at $n\in L$ by
\begin{equation}
 A_n^C(F)=[X^n]F(V(n)+\varepsilon),
 \label{mut:incoming}
\end{equation}
where $\varepsilon$ is a sufficiently small generic displacement.  This
definition is made at the finite root order capable of contributing to
$X^n$.  If the support of $F$ lies in a finite union of translates of
$C^+$, only finitely many predecessors of $n$ occur.  Any wall separating
two sufficiently small displacements has root $r$ with
$\Omega(r,n)=0$.  Each possible predecessor $n-jr$ has the same zero
pairing with $r$, so the wall conjugation fixes it.  Hence the coefficient
in \eqref{mut:incoming} is independent of the displacement and of a
further increase in root order.

Path-ordered wall-crossing only adds positive roots.  Thus, relative to
the coefficients in any fixed chamber, $A_n^C$ is the coefficient at $n$ plus a linear
combination of coefficients at strictly smaller exponents.  It is a
unitriangular change of coordinates on each finite cone interval.
There is consequently a unique section $\Theta_m^C$, supported in
$m+C^+$, which we call the \emph{incoming-normalized section} at $m$, such that
\begin{equation}
 A_n^C(\Theta_m^C)=\delta_{n,m}\quad(n\in L).
 \label{mut:theta-normalization}
\end{equation}
In fact the incoming coordinates determine a section uniquely among
all sections supported in a finite union of translates of $C^+$.
If a nonzero section $G$ had every incoming coordinate zero, choose a
$\le_C$-minimal exponent $a$ with nonzero coefficient in a chamber
represented by $\vartheta$,
where $a\le_C b$ means $b-a\in C^+$.  Such an exponent exists because
an integral linear functional taking value one on $C$ is bounded below
on a finite union of translates.  Unitriangularity would give
$A_a^C(G)=[X^a]G(\vartheta)\ne0$, a contradiction.  Wall-crossing
preserves a support bound of this form, so $A_n^C(F)=0$ outside it.
Consequently $\sum_n A_n^C(F)\Theta_n^C$ is finite at every exponent:
the possible $n$ lie in finitely many cone intervals above the support
lower bounds.  It defines a section with the same incoming coordinates,
and hence equals $F$.

Write $\mathcal C_C^-$ for the all-negative chamber
$\{\vartheta:\vartheta(c)<0\text{ for all }c\in C\}$.

The next theorem is the coefficient-comparison part of
\cite[Theorem~4.7]{OAI}, with its finite-fiber proof applied to the
Hall-supported diagrams of Theorem~\ref{mut:transport}.

\begin{theorem}[Covariance of polynomial sections]
\label{mut:covariance}
Let $\mathfrak D$ and $\mathfrak D'$ be the diagrams of
Theorem~\ref{mut:transport}.  Let $F$ and $F'$ be sections whose values
$F_0$ and $F'_0$ in $\mathcal C_C^-$ and $\mathcal C_{C'}^-$ are
finite Laurent polynomials.  Suppose that
\begin{equation}
 F_0=\Ad(D_p)F'_0
 \label{mut:polynomial-exchange}
\end{equation}
in the rational quantum torus.  Then
\begin{equation}
 F'(T(\vartheta))=L_\sigma F(\vartheta),
 \qquad \operatorname{sign}\vartheta(p)=\sigma,
 \label{mut:actual-values}
\end{equation}
is an equality of actual monomial coefficients.  In particular,
\begin{equation}
 A_n^C(F)=A_{\mu_p(n)}^{C'}(F'),
 \qquad \mu_p(n)=n+[-\Omega(p,n)]_+p.
 \label{mut:incoming-covariance}
\end{equation}
\end{theorem}

\begin{proof}
Choose $\vartheta_0\in p^\perp$ with
$\vartheta_0(c)<-1$ for $c\ne p$.  On a sufficiently short transverse
segment through $\vartheta_0$, keep these inequalities and impose
$0<|\vartheta(p)|<(B+1)^{-1}$.  For every non-pure supported root,
Lemma~\ref{mut:fiber} gives
\[
 \vartheta(kp+u)\leq B|u|\,|\vartheta(p)|-|u|<0.
\]
The segment therefore crosses only the pure $p$ wall.  Its negative
end lies in $\mathcal C_C^-$; its positive end, regarded through $T$,
lies in $\mathcal C_{C'}^-$, since
$\vartheta(-p)<0$ and $\vartheta(c')<0$.

At the positive end, the old section has value
$\Ad(D_p)^{-1}F_0=F'_0$.  At the negative end, its transported value is
$S(F_0)$, whereas the new section has value
$\Ad(D_{-p})^{-1}F'_0$.  These agree by
\eqref{mut:cut-identity} and \eqref{mut:polynomial-exchange}.
Both starting comparisons are equalities of finite Laurent polynomials.

Now reach any other generic point in the same open half-space along a
path entirely contained there.  All its crossings are off the cut.
At each fixed non-$p$ degree, the wall elements and their inverses have
finite Laurent support in $Z$ by Lemma~\ref{mut:fiber}; only finitely
many walls are relevant at that degree by
\eqref{mut:degree-bound}.  Starting with a finite Laurent polynomial,
each step therefore preserves finite Laurent support in the same
fiber.  The wall correspondence of Theorem~\ref{mut:transport} makes
the two values the same Laurent polynomial in that fiber.  Its
coefficients are independent of whether it is expanded at zero or at
infinity.  This proves \eqref{mut:actual-values} throughout each
half-space.

Set $t=\Omega(p,n)=V(n)(p)$.  If $t>0$, the incoming direction is in
the positive half-space and its label is unchanged.  If $t<0$, it is
in the negative half-space, and
$T(V(n))=V(Sn)$ with $Sn=n-tp$.  If $t=0$, both pieces fix $n$, and
the independence argument for \eqref{mut:incoming} permits either
generic displacement.  These cases give
\eqref{mut:incoming-covariance}.  The map $\mu_p$ is a bijection:
adding a multiple of $p$ does not change the pairing with $p$, so its
inverse is $n\mapsto n-[-\Omega(p,n)]_+p$.
\end{proof}

The polynomial initial values supply finite Laurent fibers; a general
rational function can have different expansions in the two cones.

\subsection{Lefschetz coefficients of incoming-normalized sections}

Let $\mathcal L$ be the additive monoid of Laurent polynomials
\[
 \mathcal L=\left\{\sum_{a\geq1}b_a[a]_v:
 b_a\in\N,\ b_a=0\text{ for all but finitely many }a\right\},
 \qquad [a]_v=v^{1-a}+v^{3-a}+\cdots+v^{a-1}.
\]
It contains $0$ and $1$ and is closed under products, by the tensor
product rule for $\mathfrak{sl}_2$ characters.  We apply the recursion
of \cite[Lemma~4.3 and (4.12)]{OAI} with the local Lefschetz input from
\cite[Lemma~3.5]{DM}.  The resulting section coefficients lie in
$\mathcal L$.  Bar-invariance gives symmetry about degree zero, but
even together with coefficientwise nonnegativity it does not imply
membership in $\mathcal L$.

\begin{theorem}[Lefschetz section coefficients]
\label{mut:lefschetz}
Let $\mathfrak D$ be a consistent conical positive diagram whose wall factors
are locally finite products of $\mathbb E(-P(v)X^r)$ with
$P\in\mathcal L$.  Then every monomial coefficient of every
$\Theta_m^C$ in every chamber belongs to $\mathcal L$.
In particular, this applies to the initial stability diagram of
Proposition~\ref{geo:diagram} and to its transports in
Theorem~\ref{mut:transport}.
\end{theorem}

\begin{proof}
The local input is \cite[proof of Lemma~3.5, (43)--(44)]{DM}.
If $b=\Omega(r,a)\ne0$ and
$\epsilon=\operatorname{sign}b$, then the coefficient of $X^{a+jr}$ in
\[
 \Ad\bigl(\mathbb E(-\epsilon[k]_vX^r)\bigr)X^a
\]
is the character of
\begin{equation}
 \begin{cases}
  \bigwedge^j(V_k\otimes V_{|b|}),&k\text{ odd},\\
  \operatorname{Sym}^j(V_k\otimes V_{|b|}),&k\text{ even},
 \end{cases}
 \label{mut:jump-character}
\end{equation}
where $V_d$ is the $d$-dimensional irreducible
$\mathfrak{sl}_2$-module.  The factor $v^{jb}$ appearing before centered
multiplication cancels against
$X^aX^{jr}=v^{-jb}X^{a+jr}$.  Thus no residual shift occurs in
\eqref{mut:jump-character}.  When $b=0$, the action fixes $X^a$.
Decomposing $P$ into irreducible characters and multiplying its
commuting ray factors shows that every jump coefficient with this
crossing sign lies in $\mathcal L$.  All intermediate predecessors
have the same pairing with $r$.

We recall the coefficient recursion of \cite[Lemma~4.3]{OAI} and
induct on positive root degree.
Fix a target exponent $n$ and a generic target covector $\vartheta$.
If the support is bounded below by finitely many $a_j+C^+$, every
predecessor of $n$ lies in the finite union of intervals $[a_j,n]_C$.
Thus only finitely many increments and recursion terms can affect it.
At the finite order relevant to $n$, follow
\[
 \vartheta+sV(n),\qquad s\text{ decreasing from a sufficiently
 large value to }0.
\]
The coefficient at the starting point is $A_n^C(F)$: after rescaling
the covector by $s^{-1}$, it is a small generic displacement of $V(n)$.
Choose the path generically so that the finitely many relevant crossings
are transverse and distinct.  At a crossing with primitive root $r_i$,
put $b_i=\Omega(r_i,n)$.  If $b_i>0$ the path crosses from positive to
negative, and if $b_i<0$ it crosses in the reverse direction.  This is
exactly the sign used in \eqref{mut:jump-character}.  Moreover,
\[
 \Omega(r_i,n-jr_i)=\Omega(r_i,n)=b_i.
\]
It is therefore the favorable sign for every predecessor of $n$, not
only for the target exponent itself.

Let $\vartheta_i^-$ denote the value just before the $i$th crossing
along this path, and let $J_i(a,j)$ be the coefficient of $X^{a+jr_i}$
in its action on $X^a$.  The no-jump coefficient is $1$.  Telescoping
the successive changes of the target coefficient gives
\begin{equation}
 [X^n]F(\vartheta)=A_n^C(F)+
 \sum_i\sum_{j>0}J_i(n-jr_i,j)
       [X^{n-jr_i}]F(\vartheta_i^-).
 \label{mut:directional-recurrence}
\end{equation}
Both sums are finite at the target cone interval.  Every $J_i$ belongs
to $\mathcal L$, and every predecessor on the right has strictly
smaller root degree.  Apply \eqref{mut:directional-recurrence} to
$F=\Theta_m^C$, for which the incoming term is $0$ or $1$ by
\eqref{mut:theta-normalization}.  Induction, simultaneously over all
chambers, proves that each coefficient lies in $\mathcal L$.
\eqref{geo:walls} supplies the wall hypothesis initially,
and Theorem~\ref{mut:transport} preserves it.
\end{proof}

\section{The selected monomial sections}\label{sec:sections}

We identify $m_\lambda(Y)$ with the incoming-normalized section
$\Theta_{x_\lambda}$, where $x_\lambda=\sum_i\lambda_i d_i$.
The argument adapts \cite[Lemmas~5.2--5.7 and Theorem~5.8]{OAI}, using
positive roots in each transported cone, actual-coefficient covariance
from Theorem~\ref{mut:covariance}, and positivity in the original chart.
Rotations and pure extraction constrain incoming labels; the linear
section and domination argument then exclude the remaining mixed labels.

\subsection{Incoming coordinates and positive products}

We use the incoming coordinates of
\S\ref{mut:incoming-foundations}, suppressing the superscript $C$, and
write $F^H$ for the value in a chamber $H$.  Their unitriangularity and
uniqueness among sections supported in finite unions of cone translates give
\begin{equation}\label{sec:incoming-basis}
 \supp(\Theta_a)\subseteq a+C^+,
 \qquad A_b(\Theta_a)=\delta_{a,b},
 \qquad F=\sum_a A_a(F)\Theta_a.
\end{equation}
The expansion is finite at each exponent.  Theorem~\ref{mut:lefschetz}
gives nonnegative Laurent coefficients for every original-chart section
$\Theta_a$.  We need the following product consequence, as in
\cite[Corollary~4.5]{OAI}.

\begin{lemma}[Ordinary positivity of product coordinates]
\label{sec:products}
For any finite list $a_1,\ldots,a_k$ of lattice vectors, the incoming
coordinates of $\Theta_{a_1}\cdots\Theta_{a_k}$ belong to
$\N[v,v^{-1}]$.
\end{lemma}

\begin{proof}
To compute the coordinate at $b$, evaluate all factors in one sufficiently
small generic neighborhood of $V(b)$.  There are only finitely many tuples
of exponents above the lower bounds $a_i$ with sum $b$.  Each contributes
a product of nonnegative Laurent polynomials, multiplied by the power
of $v$ supplied by quantum-torus multiplication.  Their sum is a
nonnegative Laurent polynomial.  This argument does not assert that
these product coordinates are centered Lefschetz polynomials: the
individual powers of $v$ need not preserve the common center.
\end{proof}

\subsection{Rotations and stationary labels}

We use the anchors $d_1,\ldots,d_D$ and bridges $b_{j,i}$ of the
triangular chart from Definition~\ref{chart:triangular}, with
$1\leq j\leq i<D$.  Recall that level $i$ has
the forward list
\begin{equation}\label{sec:forward-list}
 d_i,b_{i,i},b_{i-1,i},\ldots,b_{1,i},d_{i+1},
\end{equation}
and $C$ consists of its successive differences, over all levels.
Every vertex $a$ has $a-d_1\in C^+$.  Thus a homogeneous symmetric
polynomial $P$ of degree $N$, evaluated in the graph alphabet, has
\begin{equation}\label{sec:polynomial-support}
 \supp P(Y)\subseteq Nd_1+C^+.
\end{equation}
We regard this finite polynomial as the value of its section in the
all-negative chamber.  By incoming triangularity, its incoming support
has the same lower bound.

Put $\delta_i=d_{i+1}-d_i$.  A rotation moves the bridge $b$ of
globally smallest phase, on level $i$, to the last phase and replaces its vector
by
\begin{equation}\label{sec:rotation}
 b'=b+\delta_i,
 \qquad p=b-d_i.
\end{equation}
The root basis of the new forward lists is
$-p$ together with $c+[-\Omega(p,c)]_+p$ for $c\ne p$.
Here $[t]_+=\max(t,0)$. To verify this basis change directly, the
local pairings are
\[
 \Omega(p,d_i)=\Omega(p,b)=1,\qquad
 \Omega(p,d_{i+1})=-1,\qquad \Omega(p,z)=0
\]
for every vertex $z$ outside this triple. If there is another bridge
on this level, the first surviving gap and the old last gap both have
pairing $-1$ and acquire $p$. If $b$ is the only bridge, these are
the same gap, with pairing $-2$, and it acquires $2p$. Every other
surviving gap is unchanged. The new final gap is
$d_{i+1}-b'=-p$. These are precisely the gaps of the rotated list.
The rotated vertices again form a triangular chart with the phase order
cyclically shifted and $b'$ at the last phase on level $i$. Indeed,
$\Omega(b',z)=\Omega(d_{i+1},z)$ outside the triple, while
$\Omega(b',d_i)=1$ and $\Omega(b',d_{i+1})=-1$. Thus the
independent-set construction and support bound apply in the new chart.
The local graph comparison also gives the finite polynomial identity
needed for the mutation theorem.

\begin{lemma}[Polynomial and coefficient comparison]
\label{sec:rotation-comparison}
If $Y'$ is the alphabet after one rotation, then every symmetric
polynomial $P$ satisfies
\begin{equation}\label{sec:polynomial-rotation}
 P(Y)=\Ad(D_p)P(Y'),
\end{equation}
and the incoming coordinates of the corresponding sections satisfy
\begin{equation}\label{sec:incoming-rotation}
 A_a(P(Y))=
 A_{a+[-\Omega(p,a)]_+p}(P(Y')).
\end{equation}
\end{lemma}

\begin{proof}
Outside the three vertices $d_i,b,d_{i+1}$, the old bridge has the
neighbors of $d_i$, and the new bridge has the neighbors of
$d_{i+1}$.  The root $p$ pairs trivially with every outside vertex.
The centered quantum-binomial identities are
\begin{equation}\label{sec:local-rotation}
\begin{aligned}
 \Ad(D_p)X^{d_i}&=X^{d_i}+X^b,\\
 \Ad(D_p)(X^{d_{i+1}}+X^{b'})&=X^{d_{i+1}},\\
 \Ad(D_p)X^{d_i+d_{i+1}}&=X^{d_i+d_{i+1}}.
\end{aligned}
\end{equation}
For the first two identities the relevant pairings are $1$ and $-1$;
the last pairing is zero.  Fix an independent set outside the triple.
Its monomial commutes with the conjugating factor.  The three identities
match its allowed extensions by one vertex or by the anchor pair, and
the extension by no vertex is fixed.  Summing over the outside sets
proves \eqref{sec:polynomial-rotation} for each $e_k$.  The independent-set
elements commute, so the identity holds for every $P$.
The values are finite Laurent polynomials, so Theorem~\ref{mut:covariance}
gives \eqref{sec:incoming-rotation}.
\end{proof}

Each complete period replaces every level-$i$ bridge by $b+\delta_i$
and restores the phase order. Repeating periods, with finitely many
rotations in each comparison, constrains nonzero incoming labels as follows.

\begin{lemma}[Stationary labels]\label{sec:stationary}
Let $P$ be homogeneous of degree $N$, and suppose $A_a(P(Y))\ne0$.
In the original vertex basis write
\[
 a=\sum_{i=1}^D\nu_i d_i+
   \sum_{1\leq j\leq i<D}\kappa_{j,i}b_{j,i},
 \qquad K_i=\sum_{j=1}^i\kappa_{j,i},
 \qquad K_0=K_D=0.
\]
Then
\begin{equation}\label{sec:stationary-conditions}
 K_i=0,
 \qquad \xi_{j,i}:=\Omega(b_{j,i}-d_i,a)\geq0.
\end{equation}
Moreover $a$ is fixed by every tropical rotation
$a\mapsto a+[-\Omega(p,a)]_+p$.
If $a$ has no bridge coordinates, then
$a=\sum_i\mu_i d_i$, where
$\mu_1\geq\cdots\geq\mu_D\geq0$ and $\sum_i\mu_i=N$.
\end{lemma}

\begin{proof}
For $D=1$ the support bound gives $a=Nd_1$.  Assume $D>1$ and
follow the nonzero coordinate through the successive rotations using
\eqref{sec:incoming-rotation}.  At each step express its current label
in the current vertex basis.  If $b$ on level $i$ is moved, let
$t=[-\Omega(b-d_i,a)]_+$.  Rewriting $a+t(b-d_i)$ in terms of
$b'=b+d_{i+1}-d_i$ gives
\begin{equation}\label{sec:coordinate-update}
 \kappa_b' =\kappa_b+t,
 \qquad \nu_i'=\nu_i+\kappa_b,
 \qquad \nu_{i+1}'=\nu_{i+1}-\kappa_b'.
\end{equation}
Every other coordinate is unchanged.  Each bridge coordinate, and hence
each level total $K_i$, is a nondecreasing integer along this sequence.

The transported diagram has positive roots in its current cone by
Theorem~\ref{mut:transport}. In every chart the polynomial, and hence
its incoming support, has the bound \eqref{sec:polynomial-support}.  The gap coefficient at the cut just
before $d_{i+1}$ is therefore
\begin{equation}\label{sec:cut-deficit}
 B_i=N-\sum_{j\leq i}(\nu_j+K_j)\geq0.
\end{equation}
Only a move on level $i$ changes $B_i$, and
\eqref{sec:coordinate-update} changes it by $-\kappa_b'$.
If $K_i$ were positive at some stage, then over every later complete
period the sum of the moved bridge coordinates would be at least this
positive integer.  Each such period would decrease $B_i$ by at least
one, contradicting \eqref{sec:cut-deficit}.  Thus $K_i\leq0$ at
every stage.

On a fixed level the sum of the nondecreasing bridge coordinates is
bounded above by zero.  Each individual coordinate is consequently
bounded above, since the other coordinates are bounded below by their
initial values.  All bridge coordinates eventually stabilize.  Thereafter
every $t$ is zero, and the tracked label is a fixed lattice vector
$a_*$. Its anchor coordinates in the moving basis may still change.
Replacing $b$ by $b+\ell\delta_i$ changes only anchor coordinates.
Hence the stabilized bridge coefficients and their level totals $K_i$
are also those of $a_*$ in the original vertex basis.

The \emph{event root} for the rotation of the original bridge $b_{j,i}$
in period $\ell$ is $b_{j,i}-d_i+\ell\delta_i$.
Its pairing with $a_*$ is nonnegative for all sufficiently large
$\ell$, so its slope is nonnegative.  Directly from the graph form,
\begin{equation}\label{sec:concavity}
 \Omega(\delta_i,a_*)=2K_i-K_{i-1}-K_{i+1}\geq0.
\end{equation}
Indeed, $\delta_i$ pairs by $2$ with each level-$i$ bridge, by $-1$
with bridges on either adjacent level, and by zero with the remaining
vertices.  The sequence $K_0,\ldots,K_D$ is discretely concave with
zero endpoints, and hence $K_i\geq0$.  We already know the reverse
inequality, so all its entries vanish.

Now every slope in \eqref{sec:concavity} is zero.  Thus $a_*$ has
nonnegative pairing with every original event root and with all its
period translates.  It is fixed by every earlier tropical step as well.
The tropical map is invertible, as shown after
\eqref{mut:incoming-covariance}.  Applying its inverses backwards
shows that the original label was already $a_*$, proving
\eqref{sec:stationary-conditions}.

For a pure label the pairing $\xi_{j,i}$ equals
$\mu_i-\mu_{i+1}$.  Thus its anchor coordinates decrease.  The last
inequality \eqref{sec:cut-deficit} gives $\mu_D\geq0$, and weight
preservation gives their sum $N$.
\end{proof}

A label is \emph{pure} if all its bridge coordinates vanish, and
\emph{mixed} otherwise. The conditions in the lemma do not themselves
exclude mixed labels.
For example, when $D=3$ the vector
$d_2+b_{1,2}-b_{2,2}$ has weight one, belongs to $d_1+C^+$, and
satisfies $K_i=\xi_{j,i}=0$. This example has $V(a)=0$; it illustrates
the presence of mixed labels among the stationary candidates, rather
than a nontrivial wall-crossing trajectory. Its negative bridge coordinate
will exclude it once the vertex-support bound is available.

\subsection{Extracting a pure anchor coordinate}

For a partition $\mu$ with at most $D$ parts, write
$x_\mu=\sum_i\mu_i d_i$, padding the partition with zeroes.
Rotating far enough separates the pure coefficient from every bridge.
The amount of rotation is chosen only after the finite set of possible
wall increments has been fixed.

\begin{lemma}[Pure extraction]\label{sec:pure}
If $P$ is homogeneous of degree $N$ and $\mu\vdash N$ has at most
$D$ parts, then
\begin{equation}\label{sec:pure-extraction}
 A_{x_\mu}(P(Y))=
 [z_1^{\mu_1}\cdots z_D^{\mu_D}]P(z_1,\ldots,z_D).
\end{equation}
\end{lemma}

\begin{proof}
Set $a=x_\mu$.  The possible positive wall increments affecting this
coefficient are contained in the finite set
\begin{equation}\label{sec:finite-increments}
 \mathcal R_a=\{r\in C^+:0<r\leq_C a-Nd_1\}.
\end{equation}
If this set is empty the wall argument below is vacuous.  After
$\ell$ complete periods the bridges are $b+\ell\delta_i$ and the
gap cone is $C_\ell^+$.  On the vertex lattice choose the covector
\begin{equation}\label{sec:distant-covector}
 Q_\ell(d_i)=D-i,
 \qquad Q_\ell(b-d_i)=\ell-\theta_b,
\end{equation}
where $\theta_b\in(0,1)$ is the original phase of $b$.  Extend it
arbitrarily to any auxiliary ambient directions.  Its values on the
moved vertices are $Q_\ell(b+\ell\delta_i)=D-i-\theta_b$.
They strictly decrease along every moved forward list, so $Q_\ell$
lies in the all-negative chamber for $C_\ell$.

Each cut used in these $\ell$ periods has a root
$p=b-d_i+k\delta_i$ with $0\leq k<\ell$.  Since the anchors are
independent,
\[
 Q_\ell(p)=\ell-k-\theta_b>0,
 \qquad \Omega(p,a)=\mu_i-\mu_{i+1}\geq0.
\]
Hence the entire ray $Q_\ell+sV(a)$, $s\geq0$, lies on the
identity side of every one of these cuts. At each step the construction
in Theorem~\ref{mut:transport} uses $T=\mathrm{id}$ and
$L_+=\mathrm{id}$ on this side. Induction through the finite sequence
therefore identifies the actual wall roots by the identity on lattice
vectors; Theorem~\ref{mut:covariance} identifies the section coefficients.  In particular, a wall increment capable of
altering the target coefficient lies both in $\mathcal R_a$ and in
$C_\ell^+$.  This is a statement about the contributing walls; no
inclusion between the two entire cones is asserted.

For a fixed $r\in\mathcal R_a$, use its original vertex coordinates
$\nu_i(r),\kappa_{j,i}(r)$ and set
\[
 P_i(r)=\sum_{j\leq i}\bigl(\nu_j(r)+K_j(r)\bigr).
\]
When the same vector is expressed in the basis after $\ell$ periods,
its bridge coordinates are unchanged, and its anchor coordinates are
\[
 \nu_i^{(\ell)}(r)=
 \nu_i(r)+\ell\bigl(K_i(r)-K_{i-1}(r)\bigr).
\]
Its prefix at the cut before $d_{i+1}$ is therefore
$P_i(r)+\ell K_i(r)$.  A weight-zero vector in $C_\ell^+$ has
nonpositive prefixes, so a contributing increment must satisfy
\begin{equation}\label{sec:moved-prefix}
 P_i(r)+\ell K_i(r)\leq0\qquad(1\leq i<D).
\end{equation}
Choose $\ell$ larger than every number $-P_i(r)$ in this finite
list.  Integrality in \eqref{sec:moved-prefix} then forces
$K_i(r)\leq0$ for every contributing $r$ and every $i$.

There is a quantity $q_0(r)$ independent of $\ell$ such that
\[
 Q_\ell(r)=\ell\sum_iK_i(r)+q_0(r).
\]
Increase the same integer $\ell$, if necessary, beyond all the
finitely many $q_0(r)$.  If at least one of the nonpositive $K_i(r)$
is negative, then $Q_\ell(r)<0$.  Also
\begin{equation}\label{sec:pure-pairing}
 \Omega(r,a)=\sum_{i=1}^{D-1}K_i(r)(\mu_i-\mu_{i+1})\leq0.
\end{equation}
Such a wall is never crossed by $Q_\ell+sV(a)$, since its evaluation
is strictly negative for all $s\geq0$.  In the remaining case all
$K_i(r)$ vanish, so \eqref{sec:pure-pairing} is zero.  The wall
conjugation fixes each possible predecessor $X^{a-jr}$ and has no
effect on the target coefficient, whatever its wall series is.

Only finitely many root orders are required for this target and this
finite sequence of rotations.  A sufficiently small generic perturbation
preserves all strict inequalities just used; walls parallel to the
unperturbed ray have zero pairing and still do not affect the target.
For large $s$ its coefficient is the incoming coordinate.  The preceding
argument shows that this is also its coefficient at $Q_\ell$.

Iterating Lemma~\ref{sec:rotation-comparison} and
Theorem~\ref{mut:covariance} identifies the transported section with
$P(Y_\ell)$ in the moved chart. Since $Q_\ell$ is all-negative for
$C_\ell$, its value there is this finite graph polynomial.  The target $a$ has no bridge coordinates in that chart, whereas
every product of independent-set monomials involving a bridge has a
positive coordinate there.  Thus only the anchors contribute to this
coefficient.  Restricting the independent-set alphabet to the anchors
gives the ordinary alphabet of $D$ commuting variables, since the anchors
are independent.  This proves \eqref{sec:pure-extraction}.
\end{proof}

\subsection{The linear section}

Set $U=\sum_a X^a$, the sum over the vertices. We first identify
$U$ with $\Theta_{d_1}$. Its powers will then have nonnegative incoming
coordinates; retaining the $\Theta_{x_\mu}$ summand will give the
support bound in Lemma~\ref{sec:domination}. This bound will exclude the
remaining mixed labels. To identify $U$, we show that every wall increment
capable of reaching a stationary label pairs trivially with it, so its
coefficient is unchanged.

\begin{lemma}\label{sec:linear}
The section with all-negative value $U=e_1(Y)$ is $\Theta_{d_1}$.
\end{lemma}

\begin{proof}
The case $D=1$ is immediate.  Suppose $D>1$ and $A_a(U)\ne0$.
Then $a-d_1\in C^+$, and Lemma~\ref{sec:stationary} gives
$K_i=0$ and $\xi_{j,i}\geq0$.

On level $i$, let $u_{j,i}$ denote the coefficient in $a-d_1$ of
the gap immediately after $b_{j,i}$ in \eqref{sec:forward-list}.
In particular $u_{1,i}$ is the coefficient of $d_{i+1}-b_{1,i}$.
Set $a_i=u_{1,i}$ and $a_0=0$.  The sum of the bridge coordinates
on level $i$ is its first gap coefficient minus its last.  Since this
sum is $K_i=0$, the first gap $b_{i,i}-d_i$ also has coefficient
$a_i$.  All these coefficients are nonnegative integers.

Here is the pairing calculation that will constrain them.  For
$p=b_{j,i}-d_i$, its values on the same-level bridges are $2$
before $b_{j,i}$, $1$ at that bridge, and $0$ after it.  On either
neighboring level they are $-1$ before its phase and $0$ after it.
Its values on $d_i,d_{i+1}$ are $1,-1$, and its other anchor values
are zero.  Evaluating on successive gaps cancels the end contributions
on each level, because its two end gap coefficients agree.  On the
same level the two adjacent gaps remain with negative sign; the
neighboring levels contribute the gap containing the bridge phase.
The specified phase order therefore gives
\begin{equation}\label{sec:gap-pairing}
\begin{split}
 \xi_{j,i}={}&\boldsymbol1_{i=1}-u_{j,i}
 -\begin{cases}u_{j+1,i},&j<i,\\a_i,&j=i,\end{cases}\\
 &+\begin{cases}u_{j,i-1},&j<i,\\a_{j-1},&j=i,\end{cases}
 +u_{j+1,i+1}.
\end{split}
\end{equation}
Terms with nonexistent indices are zero.  In particular, the last term
is zero when $i=D-1$.

Take the difference along each southeast diagonal:
\[
 T_{j,i}=u_{j,i}-u_{j+1,i+1}
 \qquad(1\leq j\leq i<D).
\]
Equation~\eqref{sec:gap-pairing} becomes
\begin{equation}\label{sec:gap-recurrence}
\begin{aligned}
 T_{j,j}&=\boldsymbol1_{j=1}+a_{j-1}-a_j-\xi_{j,j},\\
 T_{j,i}&=T_{j,i-1}-\xi_{j,i}&& (i>j).
\end{aligned}
\end{equation}
Each row is weakly decreasing and ends in
$T_{j,D-1}=u_{j,D-1}\geq0$.  Thus every entry of $T$ is
nonnegative.  Its row-start inequalities imply $a_1\leq1$ and
$a_j\leq a_{j-1}$ for $j>1$.  Consequently, for some
$0\leq s\leq D-1$, the sequence $a_1,\ldots,a_{D-1}$ consists
of $s$ ones followed by zeroes.  If $s=D-1$, every row-start upper
bound in \eqref{sec:gap-recurrence} is zero.  This forces $T=0$
and then $u=0$, contrary to $a_1=1$.  Hence $s<D-1$.

Every row of $T$ other than row $s+1$ has row-start upper bound
zero and is identically zero.  Row $s+1$ has upper bound one.
Its positive entries are therefore an initial string of ones, in
columns $s+1,\ldots,t$, for some $s\leq t\leq D-1$; the choice
$t=s$ means the string is empty.  The definition of $T$ gives the
diagonal recovery formula
\begin{equation}\label{sec:gap-recovery}
 u_{j,i}=\sum_{r\geq0}T_{j+r,i+r}.
\end{equation}
For $j=1$, the right side is one precisely when $1\leq i\leq t-s$.
But $u_{1,i}=a_i$ is one precisely for $1\leq i\leq s$.
It follows that $t=2s$.

In particular, all positive gap coefficients occur on levels at most
$2s$.  Equation~\eqref{sec:gap-recurrence} also shows that a positive
$\xi_{j,i}$ can occur only at the drop after the string of ones,
on level $2s+1$, if that level exists.  For $s=0$ all gap coefficients
are zero and the possible positive entry is $\xi_{1,1}$, so this
case is included.  Thus every $\xi$ on a level with a positive gap
coefficient vanishes.

It follows that every positively used gap has zero pairing with $a$.
For an interior gap the pairing is the difference of the neighboring
$\xi$ values; for the first gap it is $\xi_{i,i}$.  For the last
gap it is
\[
 \Omega(d_{i+1}-b_{1,i},a)
   =\Omega(\delta_i,a)-\xi_{1,i}=0,
\]
because $K_i=0$ for every $i$ gives $\Omega(\delta_i,a)=0$ by
\eqref{sec:concavity}.

Every positive wall increment capable of changing this coefficient
belongs to $0<r\leq_C a-d_1$.  Freeness of the gap cone implies
that $r$ uses only gaps with positive coefficient in $a-d_1$.
Hence $\Omega(r,a)=0$, and the wall conjugation fixes every possible
predecessor of $X^a$.  Transport does not change the target coefficient:
$A_a(U)=[X^a]U$.  Among the vertex exponents of $U$, a bridge is
excluded by its nonzero level total, and a pure unit vector is dominant
only when it is $d_1$.  Thus all incoming coordinates of $U$ vanish
except $A_{d_1}(U)=1$; the latter also follows directly from
\eqref{sec:pure-extraction}.  Equation~\eqref{sec:incoming-basis}
proves the lemma.
\end{proof}

\subsection{Domination and the monomial identity}

\begin{lemma}[Domination by a power of the linear section]
\label{sec:domination}
Let $\mu\vdash N$ have at most $D$ parts.  In the all-negative
chamber, $\Theta_{x_\mu}$ is a finite Laurent polynomial supported
on nonnegative vertex exponents, and
\begin{equation}\label{sec:domination-inequality}
 \frac{N!}{\prod_i\mu_i!}\,\Theta_{x_\mu}\ \leq\ U^N.
\end{equation}
The inequality is coefficientwise both in the vertex exponents and in
the powers of $v$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{sec:linear} and~\ref{sec:products}, the incoming
expansion of $U^N$ has nonnegative Laurent coefficients.  Pure extraction
computes one of them exactly:
\[
 A_{x_\mu}(U^N)
  =[z^\mu](z_1+\cdots+z_D)^N
  =\frac{N!}{\prod_i\mu_i!}>0.
\]
Every section in the expansion has nonnegative ordinary coefficients,
so retaining this summand proves \eqref{sec:domination-inequality}.
Since $U^N$ is a finite polynomial in vertex monomials with coefficients
in $\N[v,v^{-1}]$, positivity prevents cancellation outside its support
and gives finite exponent and Laurent support, with no negative vertex
coordinates, for the retained section.
The retained scalar is a positive integer, so no division or shift in
$v$ is involved.  For $N=0$ this is the identity section.
\end{proof}

\begin{theorem}[Selected monomial sections]\label{sec:monomial}
For every partition $\lambda$ with at most $D$ parts, padded by
zeroes, the original all-negative chamber value satisfies
\begin{equation}\label{sec:monomial-identity}
 m_\lambda(Y)=\Theta_{x_\lambda},
 \qquad x_\lambda=\sum_{i=1}^D\lambda_i d_i.
\end{equation}
In particular, $e_k(Y)=\Theta_{d_1+\cdots+d_k}$ for $0\leq k\leq D$.
\end{theorem}

\begin{proof}
The case $D=1$ is immediate.  Put $N=|\lambda|$.  Since a symmetric
polynomial is a polynomial in the elementary generators,
$m_\lambda(Y)$ is supported on nonnegative vertex exponents.  This
assertion uses only exponent support: the expression in elementary
generators may have negative coefficients.  Lemma~\ref{sec:domination}
gives the same support property for $\Theta_{x_\lambda}$.

By Lemma~\ref{sec:stationary}, a pure nonzero incoming label of
$m_\lambda(Y)$ must be a dominant anchor vector.  At such labels,
Lemma~\ref{sec:pure} gives coordinate one at $x_\lambda$ and zero
at every other label: the monomial symmetric polynomial contains one
copy of each distinct permutation of $\lambda$, and only one of
these permutations is dominant.  Consequently the section
\[
 F=m_\lambda(Y)-\Theta_{x_\lambda}
\]
has zero incoming coordinates at all pure labels.  Both its ordinary
and incoming support lie in $Nd_1+C^+$, and its ordinary support
has nonnegative vertex coordinates.

Suppose some incoming coordinate of $F$ is nonzero.  Choose its label
$a$ of minimum height, where the height of $a-Nd_1$ is the sum of
its nonnegative gap coordinates.  Such a minimum exists even if the
incoming expansion is infinite.  Subtracting $\Theta_{x_\lambda}$
changed only a pure incoming coordinate, so $a$ is a mixed label
satisfying $K_i(a)=0$ on every level.  A nonzero bridge-coordinate
vector with these zero level sums must have a negative coordinate.

On the other hand, incoming triangularity says that the ordinary
coefficient at $a$ is $A_a(F)$ plus contributions from strictly lower
incoming labels.  Those contributions vanish by the choice of minimum
height.  Thus $[X^a]F=A_a(F)\ne0$, contrary to the fact that every exponent in the ordinary support of
$F$ has nonnegative coordinates in the chart-vertex basis.  There are no remaining incoming coordinates,
and \eqref{sec:incoming-basis} proves \eqref{sec:monomial-identity}.
The final assertion is its specialization $m_{(1^k)}=e_k$.
\end{proof}

\section{Proof of elementary unimodality}\label{assembly:section}

We now combine the geometric wall factors, their transport, and the
selected-section identity in one chart.

\begin{proof}[Proof of Theorem~\ref{intro:main}]
Choose the embedding of $G$ in $\Gamma_D$ given by
Lemma~\ref{chart:embedding}, and let $u$ be the sum of its selected
vertices. Theorem~\ref{pot:main} and Corollary~\ref{pot:nilpotence}
supply an ordinarily admissible rigid polynomial potential with a cut
of weight one. Theorem~\ref{geo:main} applies to its generic semistable
BPS spaces. Equation~\eqref{geo:walls} and Proposition~\ref{geo:diagram}
therefore provide a consistent initial diagram with centered Lefschetz
wall multiplicities and the semistable support required for transport.

Theorem~\ref{mut:transport} transports this diagram along the chart
rotations, and Theorem~\ref{mut:covariance} compares the actual
incoming coefficients of the graph polynomials. The selected-section
identity, Theorem~\ref{sec:monomial}, gives
\[
 m_\lambda(Y)=\Theta_{x_\lambda},\qquad
 x_\lambda=\sum_{i=1}^D\lambda_i d_i,
\]
with zero parts appended to $\lambda$. By
Theorem~\ref{mut:lefschetz}, every coefficient of this incoming
section is of Lefschetz type. Lemma~\ref{chart:coefficient} now yields
\[
 v^{-|E(G)|}c_{G,\lambda}(v^2)
       =[X^u]\Theta_{x_\lambda},
\]
which proves \eqref{intro:centered}.

Set $e=|E(G)|$. The expression on the left has exponents in $[-e,e]$,
all congruent to $e$ modulo two. Since the character multiplicities on
the right are nonnegative, no extreme weight or wrong-parity term can
cancel. Its irreducible summands are thus $[e-2j+1]_v$ for
$0\le j\le\lfloor e/2\rfloor$. Multiplication by $v^e$ converts these
characters into $q^j(1+q+\cdots+q^{e-2j})$ under $q=v^2$, proving
\eqref{intro:intervals}.
\end{proof}

\section{Concluding remarks}

The Lefschetz decomposition raises a constructive question about its
highest-weight multiplicities. Set
\[
 a(h,\lambda,j)=[q^j]c_{G(h),\lambda}(q)
                -[q^{j-1}]c_{G(h),\lambda}(q)
 \quad\left(0\le j\le\lfloor |E(G(h))|/2\rfloor\right).
\]
By Theorem~\ref{intro:main}, $a(h,\lambda,j)=a_{G(h),\lambda,j}\ge0$.
\begin{question}\label{conc:counting}
Can $a(h,\lambda,j)$ be counted by a uniform family of finite objects
encoded uniquely by polynomial-length binary witnesses, with a uniform polynomial-time membership test?
\end{question}
Equivalently, is this counting function in $\#\mathrm P$, when $h$ is
encoded by its values, $\lambda$ by its parts, $j$ in binary, and invalid
inputs have value zero? This is the complexity formulation of a positive
counting rule discussed in \cite{Pak}. The geometric argument
above supplies the nonnegative multiplicities but does not provide such
a counting rule. The permutation witnesses of \cite[Section~6]{OAI}
count the elementary coefficients themselves. Their construction
terminates, but no polynomial-time bound is given for deciding the
prescribed witness condition; the question asks for efficient witnesses
for the successive differences. The verifier condition is an effectiveness requirement;
it does not by itself specify a canonical combinatorial basis.

There is also a local geometric refinement. For connected $G(h)$ on
$[n]$, Abreu and Nigro attach degree-$k$ symmetric functions
$g_{h,k}(\mathbf x;q)$ to the pieces of the decomposition theorem for
the forgetful map from the regular semisimple Hessenberg variety to
projective space \cite{ANlocal}. Their normalization is
$g_{h,k}=\omega\operatorname{ch}_q L_{h,k}$, where $L_{h,k}$ is the
graded $S_k$-multiplicity module, $q$ records half the cohomological
degree, and $\omega$ interchanges elementary and complete symmetric
functions. Replacing $k$ by $n-k$ in
\cite[Theorem~1.4, (1.2)]{HHKKO}, they satisfy
\[
 X_{G(h)}(\mathbf x;q)=\sum_{k=0}^{n-1}[n-k]_q\,
             e_{n-k}(\mathbf x)g_{h,k}(\mathbf x;q),
 \qquad [r]_q=1+q+\cdots+q^{r-1}.
\]
Their elementary positivity is the Abreu--Nigro conjecture; its
specialization at $q=1$ is proved in \cite{HHKKO}. The Hessenberg fiber has dimension $|E(G(h))|$, whereas the
relevant projective support has dimension $n-k-1$. Relative hard
Lefschetz therefore gives isomorphisms
\[
 L^{\delta_k-j}_{h,k}\cong L^{\delta_k+j}_{h,k}(j),
 \qquad \delta_k=|E(G(h))|-(n-k-1),
\]
in cohomological grading. This is a Schur Lefschetz statement, leaving
the following elementary strengthening.

\begin{question}\label{conc:local}
For $n\ge2$, $1\le k<n$ and $\lambda\vdash k$, is
\[
 v^{-\delta_k}[e_\lambda]g_{h,k}(\mathbf x;v^2)
\]
of Lefschetz type?
\end{question}
For $k=0$, the multiplicity module has only the trivial $S_0$-representation,
so the relative hard-Lefschetz statement already gives the required
scalar character. Including this term, such a Lefschetz refinement would imply
elementary unimodality of the reconstructed chromatic function: the
centers add because $(n-k-1)+\delta_k=|E(G(h))|$. It would also
strengthen the graded Abreu--Nigro positivity conjecture.
The present proof controls the reconstructed chromatic coefficients;
it does not identify the local decomposition pieces with the BPS
spaces used here. Such an identification, or a different argument
preserving the elementary grading on those pieces, would address this
additional question.

\section*{AI statement}
This work arose through continuous collaboration between the author and
AI models. GPT 6 Pro and Claude Fable 5.1 assisted with mathematical
exploration, proof development and checking, and manuscript drafting and
revision. The author takes full responsibility for all mathematical
results and the contents of this manuscript.
\section*{Statements and declarations}
\noindent\textbf{Funding.} The author received no funding for this research.

\noindent\textbf{Competing interests.} The author has no competing interests to declare.

\noindent\textbf{Data availability.} This article presents theoretical results
and does not rely on external datasets.

\end{document}